\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{cite}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\usepackage[figure]{hypcap}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Lattice sphere packings of density d\string^(3-o(1)) 2\string^(-d) in high dimensions},
            pdfauthor={Qiyuan Gu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}

\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{section}{Section}{Sections}
\Crefname{figure}{Figure}{Figures}
\Crefname{example}{Example}{Examples}
\numberwithin{equation}{section}

\newcommand{\covol}{\operatorname{covol}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\op}{\mathrm{op}}
\newcommand{\fm}{\mathfrak m}
\newcommand{\T}{\mathsf T}

\title{Lattice sphere packings of density $d^{3-o(1)}2^{-d}$\\ in high dimensions}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA.
\texttt{phoenix1203@uchicago.edu}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct lattice sphere packings in every sufficiently large dimension $d$ with density at least
$d^3 2^{-d}\exp\big(-C_*(\log d)^{2/3}(\log\log d)^{1/3}\big)$, where $C_*=3(169\pi/336)^{1/3}$. This disproves an upper bound conjectured by Venkatesh. The previous lower bound of Gargava, Gr\"obner and Simkin was of order $d^2\log\log d\,2^{-d}$.
An abelian group $G$ of order $d^{1-o(1)}$ acts faithfully by orthogonal automorphisms on our lattice $\Lambda$. The fixed space has dimension $d^{1-o(1)}$ and supplies $d^{2-o(1)}$ independent invariant quadratic forms. To control small orbits, we bound $\covol(\Lambda\cap V)$ from below for every sum $V$ of rational isotypic components.
\end{abstract}

\section{Introduction}

How large a ball centred at the origin can avoid all nonzero points of a unimodular lattice? If its radius is $r$, the balls of radius $r/2$ about all the lattice points have disjoint interiors. Thus, writing $\kappa_d$ for the volume of the unit ball in $\R^d$, the lattice packing density $\Delta_d^L$ satisfies
\[
  2^d\Delta_d^L=\sup_\Lambda
   \frac{\kappa_d\lambda_1(\Lambda)^d}{\covol(\Lambda)},
\]
where $\lambda_1(\Lambda)$ denotes the shortest nonzero vector length and the supremum ranges over full-rank lattices. We write $\Delta_d$ for the supremum of the upper densities of arbitrary packings of congruent balls in $\R^d$. We use natural logarithms and write
\[
 T=\log d,\qquad H=\log T,\qquad R_d=T^{2/3}H^{1/3}.
\]

\begin{theorem}\label{thm:main}
For every sufficiently large integer $d$,
\[
   \Delta_d\ge\Delta_d^L\ge 2^{-d}d^3\exp(-C_*R_d),
   \qquad C_*=3(169\pi/336)^{1/3}.
\]
\end{theorem}

\Cref{thm:main} disproves Venkatesh's conjectured upper bound $\Delta_d^L\le d^2(\log d)^{O(1)}2^{-d}$, recorded by Abuya, Gargava and Zhao~\cite[\S1, p.~2]{AGZ26}. Indeed, for every fixed $A\in\R$,
\[
     \frac{2^d\Delta_d^L}{d^2(\log d)^A}
       \ge \exp(T-C_*R_d-AH)=\exp\big((1-o(1))T\big)\longrightarrow\infty .
\]

\begin{theorem}[Refinement]\label{thm:refined}
For every sufficiently large integer $d$,
\[
\begin{gathered}
  \Delta_d\ge\Delta_d^L\ge 2^{-d}d^3\exp\!\left(-C_*R_d\,\Xi(H)\right),\\[4pt]
  \text{where}\qquad \Xi(H)=1-\frac{76}{273}\frac{\log H}{H}
            +\frac{32}{91}\frac{\log\log H}{H}
            +O\!\left(\frac1H\right).
\end{gathered}
\]
\end{theorem}

Doubling the radii in a saturated packing covers $\R^d$, giving $\Delta_d\ge2^{-d}$. See Cohn~\cite[\S1]{Coh17} for a survey of sphere packing and Conway and Sloane~\cite[Chs.~1--2]{CS99} for lattice packings.

Minkowski~\cite[\S15, (86)]{Min05} proved $2^d\Delta_d^L\ge2\zeta(d)$ for $d\ge2$, and the Minkowski--Hlawka theorem~\cite{Hla43} extends the bound to centrally symmetric convex bodies. Rogers~\cite{Rog47} obtained a bound linear in $d$, Davenport and Rogers~\cite{DR47} improved the constant, and Ball~\cite{Bal92} proved $2^d\Delta_d^L\ge2(d-1)\zeta(d)$. Lattice symmetries improve the count by forcing short vectors to occur in large orbits. In dimensions divisible by four, Vance~\cite[(1.1)]{Van11} used the $24$ Hurwitz units to raise the asymptotic coefficient from $2$ to $6/e$. Venkatesh~\cite[Theorem~1]{Ven13} proved $2^d\Delta_d^L\ge65963d$ in all sufficiently large dimensions and obtained a bound of order $d\log\log d$ in infinitely many dimensions using a growing group of roots of unity acting freely on nonzero vectors.

One can also fix the lattice and vary the ellipsoid. A linear change of variables takes an origin-centred ellipsoid to a ball and preserves packing density. Klartag~\cite{Kla26} used a stochastic deformation of the ellipsoid to obtain a bound of order $d^2$ for $2^d\Delta_d^L$. Combining this deformation with cyclotomic symmetries, Abuya, Gargava and Zhao~\cite[Theorem~1.1]{AGZ26} obtained a bound of order $d^2\log\log d$ in infinitely many dimensions. Gargava, Gr\"obner and Simkin~\cite[Theorem~1.1]{GGS26} extended this bound to all sufficiently large dimensions.

The third power of $d$ comes from the product of an orbit size and a dimension. For an abelian group $G$ of odd order $M$ acting orthogonally on $\R^d$, let $m=\dim((\R^d)^G)$ and $q=\dim Q_0$, where
\[
 Q_0=\{X\in\R^{d\times d}: X=X^\T,\ \tr X=0,\ Xg=gX\ \text{for all }g\in G\}
\]
is the space of traceless invariant quadratic forms. An orbit gives one constraint on an invariant ellipsoid, but symmetry can sharply reduce $q$. In the regular representation on $\R^G$, an invariant symmetric matrix has entries $a_{x-y}=a_{y-x}$, leaving only $(M+1)/2$ of its $M(M+1)/2$ parameters. Adjoining trivial summands increases $m$. The fixed space alone gives $q\ge m(m+1)/2-1$,
yet each nonzero vector there has just two images under $\{\pm1\}G$.

Gargava, Gr\"obner and Simkin~\cite[\S\S1.3 and~2.3]{GGS26} glue cyclotomic components by congruences that impose extra divisibility on vectors of proper support. Their nontrivial components have a common multiplicity, with extra trivial summands to adjust the dimension. Our construction requires both $M$ and $m$ to be $d^{1-o(1)}$, with large section covolumes in the fixed space and in every proper sum of isotypic components containing it. We take a product of elementary abelian groups of distinct prime exponents and vary the multiplicity of a character according to the factors on which it is trivial.

For instance, if $\R^{2m}=V_1\oplus V_2$ is an orthogonal sum of two $m$-planes, the ball of volume one centred at the origin meets each plane in a ball of volume $\kappa_m/\sqrt{\kappa_{2m}}=2^{m/2+O(\log m)}$. We want both sections of a unimodular lattice $\Lambda$ to have large covolume. If the planes are rational with respect to $\Lambda$ and $D_i=\covol(\Lambda\cap V_i)$, then
\[
   D_1D_2=[\Lambda:(\Lambda\cap V_1)\oplus(\Lambda\cap V_2)].
\]
The index is one if $\Lambda$ is the sum of its two sections. On the right of \Cref{fig:lattice-sections} the lattice $\Lambda'=\{(a,b)/\sqrt5:(a,b)\in\Z^2,\ a\equiv2b\pmod5\}$ has orthonormal basis $(2,1)/\sqrt5$, $(-1,2)/\sqrt5$. Its two axial sections generate $\sqrt5\,\Z^2$, a sublattice of index five.

\begin{figure}[!ht]
  \centering
  \includegraphics[width=.76\linewidth]{lattice-sections.pdf}
  \caption{The same square lattice in two orientations. Both fundamental squares have area one. The circles mark the nearest nonzero lattice points on the axes. Rotation increases the spacing on each axis from $1$ to $\sqrt5$ while the shortest vector length remains one.}
  \label{fig:lattice-sections}
\end{figure}

\Needspace{16\baselineskip}
For a $G$-invariant lattice $\Lambda$ let $\R^d=\bigoplus_{i\in\mathcal I}V_i$ be its rational isotypic decomposition extended to $\R$. For $S\subseteq\mathcal I$ write $V_S=\bigoplus_{i\in S}V_i$ and $d_S=\dim V_S$.

\begin{theorem}\label{thm:sym}
Consider a family of unimodular lattices $\Lambda=\Lambda_d\subset\R^d$ indexed by integers $d$ tending to infinity. In each dimension let $G=G_d$ be an abelian group of odd order $M<d$ acting faithfully by linear isometries on $\Lambda$. Suppose that each rational irreducible constituent of $\Q\Lambda$ has multiplicity at least two, that $M=d^{1-o(1)}$ and $q=d^{2-o(1)}$, and that there are numbers $\tau_d$ with $\tau_d/\log d\to\infty$ such that
\begin{equation}\label{eq:criterion}
 2\log\covol(\Lambda\cap V_S)\ \ge\
 d_S\log\frac{d}{d_S}+\tau_d\min\{|S|,|\mathcal I\setminus S|\}
\end{equation}
for every nonempty proper subset $S$ of $\mathcal I$ in each dimension. Then
\[
             2^d\Delta_d^L\ \ge\ (1-o(1))\,\frac{Mq}{e}.
\]
\end{theorem}

\begin{theorem}[Construction]\label{thm:construction}
For every sufficiently large integer $d$ there is a unimodular lattice in $\R^d$ with a faithful orthogonal action of an abelian group $G$ of odd order $M<d$. Every rational irreducible constituent occurs with multiplicity at least two. For some $\tau_d$ with $\tau_d/\log d\to\infty$, \eqref{eq:criterion} holds for every nonempty proper $S\subset\mathcal I$. The group order and the dimension $m$ of the fixed space satisfy
\[
           \log(d/M)=o(R_d),\qquad \log(d/m)=O(R_d).
\]
\end{theorem}

Since $R_d=o(\log d)$, \Cref{thm:construction} gives $M,m=d^{1-o(1)}$. The bounds $m(m+1)/2-1\le q\le d(d+1)/2$ give $q=d^{2-o(1)}$. Applying \Cref{thm:sym} and using $q\ge m^2/2$ for $m\ge2$, we obtain
\begin{equation}\label{eq:loss}
   \log\frac{d^3}{2^d\Delta_d^L}
     \le \log\frac dM+2\log\frac dm+\log(2e)+o(1).
\end{equation}
Thus $\Delta_d^L\ge 2^{-d}d^3\exp(-O(R_d))$.

\Cref{sec:average,sec:motion} prove \Cref{thm:sym} by averaging on each support and applying a maximum principle in $Q_0$. For \Cref{thm:construction}, \Cref{sec:product} reduces the section estimates to one prime at a time. \Cref{sec:regular,sec:quotient} give the local lattices, and \Cref{sec:mult} assembles them. Finally \Cref{sec:density} evaluates \eqref{eq:loss} to prove \Cref{thm:main,thm:refined}.
The public repository \url{https://github.com/FireflySentinel/wp-open-math-problem-llm-experiment/tree/main/lattice-sphere-packing} contains a Lean formalization of the proof.

\section{Lattice sections and support averages}\label{sec:average}

Let $G$ be a finite abelian group of order $M$ acting orthogonally on $\R^d$ and preserving a lattice $\Lambda$. In the decomposition
\[
  \Q\Lambda=\bigoplus_{i\in\mathcal I} W_i^{\oplus r_i}
\]
the $W_i$ are pairwise nonisomorphic irreducible rational representations. By the decomposition of $\Q[G]$ into cyclotomic fields~\cite[\S1, (1)]{PW50}, we may identify $W_i$ with a field $K_i$ on which $G$ acts through a character $G\to K_i^\times$. Distinct $W_i$ correspond to disjoint Galois orbits of characters, so the real spans $V_i$ of the isotypic components are mutually orthogonal.

The \emph{support} of $v=\sum_i v_i$ is the set of indices $i$ for which $v_i\ne0$. A nonidentity scalar in $K_i^\times$ fixes no nonzero vector in $V_i$, since its difference from $1$ is invertible. Thus the stabilizer of $v$ is the intersection of the kernels of the $W_i$ for $i\in\supp v$. In a faithful action a vector of full support has trivial stabilizer. If $M$ is odd, its orbit under $\{\pm1\}G$ has size $2M$, since no element of odd order takes a nonzero vector to its negative. A proper support can also give an orbit of size $2M$. We count all vectors of proper support separately, since \eqref{eq:criterion} controls their total contribution.

Each section $\Lambda\cap V_S$ has full rank in $V_S$ by rationality. Write $D_S=\covol(\Lambda\cap V_S)$, with $D_\varnothing=1$. Gargava, Gr\"obner and Simkin~\cite[Theorem~2.3]{GGS26} give an analogue of Siegel's mean value formula~\cite[(2)]{Sie45} for cyclotomic lattices. Their proof for products of number fields gives the following version, in which the denominator for vectors of support exactly $S$ is the covolume of the whole section.

\begin{lemma}\label[lemma]{lem:average}
Suppose $r_i\ge2$ for every $i\in\mathcal I$. There is a random $G$-invariant lattice $\Gamma$ with $\covol(\Gamma\cap V_S)=D_S$ for every $S\subseteq\mathcal I$ such that
\begin{equation}\label{eq:average}
  \E\!\sum_{\substack{v\in\Gamma\\ \supp v=S}} F(v)
     =\frac1{D_S}\int_{V_S} F(v)\,dv
\end{equation}
for every nonempty $S\subseteq\mathcal I$ and every bounded measurable function $F$ of compact support on $V_S$.
\end{lemma}

\begin{proof}
By rationality, $\Lambda_i=\operatorname{pr}_{V_i}\Lambda$ is a full lattice in $V_i$ contained in $K_i^{r_i}$, and $\Lambda$ has finite index in $\bigoplus_i\Lambda_i$. These are the hypotheses of the product case in~\cite[pp.~37--38, (43)]{GGS26}. We take $\Gamma=g\Lambda$ with the invariant probability distribution on the orbit of $\Lambda$ under
\[
  \mathcal G=\prod_{i\in\mathcal I}\operatorname{SL}_{r_i}(K_i\otimes_{\Q}\R).
\]
Every $g\in\mathcal G$ commutes with $G$ and has real determinant one on each $V_i$. Thus $\Gamma$ is $G$-invariant and has the prescribed section covolumes.

For nonnegative Borel $F$, we apply their formula to the function equal to $F$ on vectors of support $S$ and zero elsewhere. It vanishes at the origin, agrees with $F$ almost everywhere on $V_S$ and vanishes almost everywhere on every other $V_T$. The calculation following their formula identifies the coefficient of the remaining integral as $D_S^{-1}$. Linearity and completion give \eqref{eq:average} in the stated generality.
\end{proof}

For \Cref{thm:sym} we dilate $\Lambda$ by $(d\kappa_d)^{1/d}$, giving section covolumes $\widetilde D_S=(d\kappa_d)^{d_S/d}D_S$. For $S\ne\varnothing$, Stirling's formula gives
\[
 \log\frac{\kappa_{d_S}}{\widetilde D_S}
 =\frac{d_S}2\log\frac d{d_S}-\log D_S+O(\log d).
\]
Thus, by \eqref{eq:criterion},
\begin{equation}\label{eq:small}
 \frac{\kappa_d}{\widetilde D_{\mathcal I}}=\frac1d,\qquad
 \sum_{\varnothing\ne S\subsetneq\mathcal I}\frac{\kappa_{d_S}}{\widetilde D_S}
       =o(d^{-2}).
\end{equation}
Indeed for $h=\min(|S|,|\mathcal I\setminus S|)\ge1$ there are at most $2d^h$ such $S$, and each contributes at most $\exp(-h\tau_d/2+O(\log d))$.

\section{Orbit constraints and ellipsoid volume}\label{sec:motion}

For $x\in Q_0$ put $A_x=I_d+\sqrt{2/q}\,x$. We seek an ellipsoid $v^\T A_xv\le1$ with no nonzero lattice point in its interior. Since $A_x$ commutes with $G$, the constraints $v^\T A_xv\ge1$ reduce to one per $\{\pm1\}G$-orbit (cf.~\cite[Lemma~3.3]{AGZ26}). We use $\langle x,y\rangle=\tr(xy)$ and $|x|^2=\tr(x^2)$. When $A_x$ is positive definite, the ellipsoid has volume $\kappa_d/\sqrt{\det A_x}$. For small $\|\sqrt{2/q}\,x\|_{\op}$, the identity $\tr x=0$ gives
\[
  -\tfrac12\log\det A_x
    =\bigl(1+O(\|\sqrt{2/q}\,x\|_{\op})\bigr)\frac{|x|^2}{2q}.
\]

The stochastic deformations of Klartag~\cite{Kla26} and Gargava, Gr\"obner and Simkin~\cite{GGS26} suggest bounding the probability of reaching a hyperplane in terms of its distance from the origin. For a standard normal variable $\xi$, let
\[
   \phi_t(b)=2\Prob\{\sqrt{2t}\,\xi\ge b\},\qquad
   \Phi_t(b)=\int_0^t\phi_u(b)\,du
   \qquad(t>0,\ b\ge0),
\]
with $\Phi_0(b)=0$. In Brownian exploration of a polytope from the origin, $\phi_t(b)$ bounds the probability of reaching a hyperplane at distance $b$ by time $2t$.

For a bounded polytope in $Q_0$ containing the origin in its interior, let $b_i$ be the distances from the origin to the bounding hyperplanes. For each $s>0$, \Cref{lem:motion} gives a point $x$ in the polytope with $|x|^2/(2q)\ge s-q^{-1}\sum_i\Phi_s(b_i)$. Integration over the shell in \Cref{lem:shell} gives a factor $2e^s$ in the bound for $\E\sum_i\Phi_s(b_i)$. With one constraint per orbit of full support, \eqref{eq:average} and \eqref{eq:small} give the leading term $2e^s/(2Md)$. Normalization by the covolume $d\kappa_d$ subtracts $\log d$. At the maximizing value $s=\log(qdM)$ we have
\[
                s-\frac{e^s}{qdM}-\log d=\log(Mq/e).
\]

The bound in \Cref{lem:motion} follows from Aubrun's estimates~\cite[Propositions~1, 3 and~4]{Aub26} applied to $|x|^2/2$ and the reflection principle. Our proof uses the heat equation on each face, where every active constraint contributes $\Phi_t(0)=t$.

\begin{lemma}\label[lemma]{lem:motion}
Let $C$ be a bounded polytope in a Euclidean space of dimension $q$, given by inequalities $\langle\eta_i,x\rangle\le b_i$ with $|\eta_i|=1$ and $b_i>0$. For every $s>0$,
\[
      \max_{x\in C}\frac{|x|^2}{2}\ \ge\ qs-\sum_i\Phi_s(b_i).
\]
\end{lemma}

\begin{proof}
For $t,b>0$ the Gaussian integral gives $\partial_t\phi_t(b)=\partial_b^2\phi_t(b)$. Integrating in time and using $\phi_{0+}(b)=0$ gives
$\partial_b^2\Phi_t(b)=\phi_t(b)=\partial_t\Phi_t(b)$. On the boundary we have $\Phi_t(0)=t$.

Write $y_i=b_i-\langle\eta_i,x\rangle$ and consider
\[
       U(t,x)=qt+\tfrac12|x|^2-\sum_i\Phi_t(y_i)
       \qquad(0\le t\le s,\ x\in C).
\]
At a point $x\in C$ let $J=\{i:y_i=0\}$ and $E=\bigcap_{i\in J}\eta_i^\perp$. A neighbourhood of $x$ in $x+E$ lies in $C$. Along this face each $\Phi_t(y_i)$ with $i\in J$ equals $t$. Let $P_E$ denote orthogonal projection onto $E$ and $\Delta_E$ the Laplacian along $E$. For $t>0$,
\[
  (\partial_t-\Delta_E)U
       =q-\dim E-|J|-\sum_{i\notin J}
          (1-|P_E\eta_i|^2)\phi_t(y_i)\le0.
\]
Indeed $|J|\ge q-\dim E$. For $\delta>0$ the continuous function $U-\delta t$ attains its maximum on $[0,s]\times C$. At a maximum with $t>0$ its time derivative would be nonnegative, using the left derivative at $s$, and its Laplacian along $E$ nonpositive. This contradicts the strict inequality for $U-\delta t$. Comparing $(s,0)$ with the maximum at time zero and letting $\delta\downarrow0$ proves the lemma.
\end{proof}

For the rest of this section we take
\[
    s=\log(qdM),\qquad \varepsilon=40\sqrt{ds/q},\qquad R=1+2\varepsilon.
\]
Under the hypotheses of \Cref{thm:sym}, $s\sim4\log d$ and $s\varepsilon=o(1)$. By Vershynin~\cite[Lemmas~5.2 and~5.4]{Ver12}, there is a $1/4$-net $\mathcal N$ of the unit sphere in $\R^d$ with $|\mathcal N|\le9^d$ and $\|x\|_{\op}\le2\max_{\omega\in\mathcal N}|\omega^\T x\omega|$ for every symmetric $x$. We impose
\begin{equation}\label{eq:net}
   |\omega^\T x\omega|\le B,\qquad
   B=\tfrac12\varepsilon\sqrt{q/2},\qquad \omega\in\mathcal N .
\end{equation}
These inequalities define a bounded polytope in $Q_0$ on which $\|\sqrt{2/q}\,x\|_{\op}\le\varepsilon$. Each bounding hyperplane has distance at least $B$ from zero since $|\omega\omega^\T|=1$. The Gaussian tail bound gives
\[
   2|\mathcal N|\phi_s(B)\le 4\cdot9^d e^{-B^2/(4s)}
          \le e^{-40d}.
\]
Since $\Phi_s(B)\le s\phi_s(B)$, the sum of $\Phi_s(b_i)$ over the half-spaces in \eqref{eq:net} is at most $2|\mathcal N|\Phi_s(B)\le s e^{-40d}$. For a standard Gaussian $Z$ in $Q_0$, each $\omega^\T Z\omega$ has variance at most one. The same tail bound thus shows that $x=\sqrt{2t}\,Z$ violates \eqref{eq:net} with probability at most $e^{-40d}$ for $0\le t\le s$.

Let $P_0$ be the orthogonal projection onto $Q_0$. For $|v|>1$, the distance from the origin to the hyperplane $v^\T A_xv=1$ is
\[
 b_v=\sqrt{q/2}\,\frac{|v|^2-1}{|P_0(vv^\T)|}.
\]
The matrix $M^{-1}\sum_{g\in G}(gv)(gv)^\T$ has positive trace and rank at most $M<d$, so its traceless part $P_0(vv^\T)$ is nonzero. Both the constraint and $\Phi_s(b_v)$ are constant on each $\{\pm1\}G$-orbit.

\begin{lemma}\label[lemma]{lem:shell}
Uniformly over subspaces $V$ of dimension $j\ge1$,
\[
   \int_{v\in V,\ 1<|v|\le R}\Phi_s(b_v)\,dv
         \le (2+o(1))\kappa_j e^s .
\]
\end{lemma}

\begin{proof}
Let $0<t\le s$ and $Y=2\sqrt{t/q}\,Z$. For $x=\sqrt{2t}\,Z$ we have $A_x=I_d+Y$. The Gaussian coordinate normal to the hyperplane for $v$ has variance $2t$, so
\[
   \tfrac12\phi_t(b_v)=\Prob\{v^\T(I_d+Y)v\le1\}.
\]
Integrating over $1<|v|\le R$ in $V$ gives the expected volume of the part of this shell satisfying the quadratic inequality. By \eqref{eq:net}, the contribution of $\{\|Y\|_{\op}>\varepsilon\}$ to this expectation is at most $\kappa_j R^j e^{-40d}=o(\kappa_j)$. On the complementary event the entire ellipsoid in $V$ has volume $\kappa_j\det(I_V+Y_V)^{-1/2}$, where $Y_V$ is the compression to $V$.

For the orthogonal projection $P$ onto $V$ we have $\tr Y_V=\langle P,Y\rangle$ and $|Y_V|\le|Y|$. On $\{\|Y\|_{\op}\le\varepsilon\}$, Taylor's formula gives
\[
 -\tfrac12\log\det(I_V+Y_V)
 \le -\sqrt{t/q}\,\langle P,Z\rangle
       +(1+O(\varepsilon))\,\frac tq |Z|^2 .
\]
The linear term is centred Gaussian of variance at most $tj/q$, and $|Z|^2$ is a sum of $q$ independent squared standard normal variables. By Cauchy--Schwarz the expectation of the exponential of the right hand side is at most
\[
    e^{tj/q}\big(1-4(1+O(\varepsilon))t/q\big)^{-q/4}
    =\exp\!\left(t+O(sd/q+s\varepsilon+s^2/q)\right)
    =(1+o(1))e^t .
\]
Multiplying by $2\kappa_j$ and integrating in $t$ proves the assertion.
\end{proof}

\begin{proof}[Proof of \Cref{thm:sym}]
Applying \Cref{lem:average} to $(d\kappa_d)^{1/d}\Lambda$ gives a random lattice $\Gamma$ of covolume $d\kappa_d$. If $N_0$ counts its nonzero points in the closed unit ball, then by \eqref{eq:average} and \eqref{eq:small},
\[
 \E N_0=\sum_{\varnothing\ne S\subseteq\mathcal I}\frac{\kappa_{d_S}}{\widetilde D_S}
   =\frac1d+o(d^{-2}).
\]
In the shell $1<|v|\le R$ we retain all vectors of proper support and one representative per $\{\pm1\}G$-orbit of full support (cf.~\cite[(8)]{GZ07}). Let $\Sigma$ be the sum of $\Phi_s(b_v)$ over the retained vectors. Each orbit of full support contributes $2M$ equal terms to the sum over all vectors in the shell. Thus \eqref{eq:average}, \Cref{lem:shell} and \eqref{eq:small} give
\[
  \E\Sigma\le(2+o(1))e^s\left(\frac1{2Md}+o(d^{-2})\right)=(1+o(1))q.
\]
Since
\[
 \E[\Sigma\mid N_0=0]\le\frac{\E\Sigma}{1-\E N_0}\le(1+o(1))q,
\]
some realization of $\Gamma$ has no nonzero point in the closed unit ball and satisfies $\Sigma\le(1+o(1))q$.

Applying \Cref{lem:motion} to the retained half-spaces together with \eqref{eq:net} gives an $x$ with $|x|^2/(2q)\ge s-1-o(1)$ and $\|\sqrt{2/q}\,x\|_{\op}\le\varepsilon$. The matrix $A_x$ is positive definite. Every nonzero $v\in\Gamma$ satisfies $v^\T A_xv\ge1$, by invariance in the shell and by $(1-\varepsilon)R^2>1$ outside it. Since $\tr x=0$, expansion of the logarithm on the eigenvalues gives
\[
   -\tfrac12\log\det A_x
      \ge(1-O(\varepsilon))\frac{|x|^2}{2q}
      \ge s-1-o(1).
\]
The shortest nonzero vector of $A_x^{1/2}\Gamma$ has length at least one. Its packing by balls of radius $1/2$ therefore gives
\[
   2^d\Delta_d^L\ge\frac1{d\sqrt{\det A_x}}
       \ge\frac{e^{s-1-o(1)}}d=(1-o(1))\frac{Mq}{e}.\qedhere
\]
\end{proof}

\section{Sections for a product of groups}\label{sec:product}

Let $G=\prod_{j=1}^n A_j$, where $A_j=\F_{p_j}^k$ and the $p_j$ are distinct odd primes. In the regular representation of $A_j$ the trivial character gives the constants. Each nontrivial character takes values in the $p_j$th roots of unity. Galois conjugation multiplies the corresponding linear functional by any nonzero scalar, so the remaining rational constituents are indexed by the lines $\lambda$ of the dual $\widehat A_j$. Write $\mathcal D_j$ for this set of lines and $E_j=p_j^k-1$. For a choice $0\ne\xi_\lambda\in\lambda$ the corresponding real space and lattice are
\[
  V_\lambda=\{f\circ\xi_\lambda:f\in\R^{\F_{p_j}},\
           \textstyle\sum_y f(y)=0\},\qquad
  Z_\lambda=V_\lambda\cap\Z^{A_j}.
\]
Translation by $a$ sends a function $F(x)$ to $F(x-a)$. We use on $V_\lambda$ the ordinary inner product on functions multiplied by the constant making $Z_\lambda$ unimodular.

Galois conjugation acts independently at distinct primes by the Chinese remainder theorem. Thus the rational irreducible constituents of $G$ are indexed by
\[
 \mathcal I_n=\prod_{j\le n}(\{0\}\cup\mathcal D_j).
\]
For an index $\mathbf i=(i_1,\ldots,i_n)\in\mathcal I_n$ put $I(\mathbf i)=\{j:i_j=0\}$. Choose positive integral multiplicities $u_I$ for $I\subseteq[n]=\{1,\ldots,n\}$. The isotypic component at $\mathbf i$ and its reference lattice are
\[
 V_{\mathbf i}=\R^{u_I}\otimes\bigotimes_{j\notin I}V_{i_j},
 \qquad R_{\mathbf i}=\Z^{u_I}\otimes\bigotimes_{j\notin I}Z_{i_j},
 \qquad I=I(\mathbf i).
\]
The group acts trivially on the first factor. Equip each $V_{\mathbf i}$ with the tensor product inner product and take the orthogonal direct sum. Then $R=\bigoplus_{\mathbf i}R_{\mathbf i}$ and all its lattice sections $R\cap V_S$ have covolume one. The components with a given $I$ have total dimension $w_I$, and the entire representation has dimension $W$, where
\begin{equation}\label{eq:weights}
       W=\sum_{I\subseteq[n]}w_I,\qquad
       w_I=u_I m_I,\qquad m_I=\prod_{j\notin I} E_j .
\end{equation}
In particular the fixed space has dimension $w_{[n]}=u_{[n]}$.

Fixing all coordinates of $\mathbf i$ except $i_j$ gives a \emph{fibre} $\mathfrak F$. Put $J=\{h\ne j:i_h=0\}$ and $I=J\cup\{j\}$. The direct sum of the $V_{\mathbf i}$ indexed by $\mathfrak F$ is $W_{j,J}\otimes Y_{\mathfrak F}$, where
\begin{equation}\label{eq:fibre}
 W_{j,J}=\Big(\R^{u_J}\otimes\bigoplus_{\lambda\in\mathcal D_j}V_\lambda\Big)
             \oplus\R^{u_I},\qquad
 Y_{\mathfrak F}=\bigotimes_{h\notin I}V_{i_h}.
\end{equation}
Denote the reference lattices in these spaces by $R_{j,J}$ and $Z_{\mathfrak F}$, respectively. We change the lattice in $W_{j,J}$, leaving $Z_{\mathfrak F}$ unchanged.

For $S\subseteq\mathcal I_n$ put $S_{\mathfrak F}=S\cap\mathfrak F$. Let $e$ indicate whether the unique index in $\mathfrak F$ with $i_j=0$ belongs to $S$, and let $t$ be the fraction of lines in $\mathcal D_j$ whose indices in $\mathfrak F$ belong to $S$. Each index in $S$ contributes its entire isotypic component to $V_S$, including all copies of the constituent.

For a lattice $\Gamma$ in a specified metric we write
\[
 \mathcal H_\Gamma(S)=2\log\covol(\Gamma\cap V_S),\qquad
 \mathcal H_\Gamma(\varnothing)=0 .
\]
On a fibre we identify its indices with their $j$th coordinates. Given local lattices $\mathfrak L_{j,J}\subset W_{j,J}$, we seek a single $G$-invariant lattice $\Lambda$ for which
\begin{equation}\label{eq:sum}
 \mathcal H_\Lambda(S)
   =\sum_{j=1}^n\ \sum_{\mathfrak F}
      \dim Y_{\mathfrak F}\,\mathcal H_{\mathfrak L_{j,J}}(S_{\mathfrak F})
 \qquad (S\subseteq\mathcal I_n).
\end{equation}
The inner sum runs over the fibres obtained by varying $i_j$. For $c=\dim V_S$, we will deduce \eqref{eq:criterion} from a lower bound for $\mathcal H_\Lambda(S)-c\log(W/c)$ proportional to $\min(c,W-c)$.

Within a fibre the choice of nonzero lines contributes an entropy term involving $\phi(t)=t\log(1/t)$, with $x\log(C/x)=0$ at $x=0$ for $C>0$. The two factors $e(1-t)$ and $(1-e)t$ distinguish the ways membership in $S$ can change when $i_j$ is set to zero. We will use local bounds of the form
\begin{equation}\label{eq:local}
\begin{aligned}
 \mathcal H_{\mathfrak L_{j,J}}(S_{\mathfrak F})\ \ge\ &
      u_J E_j\phi(t)+u_I\big[a_{j,I}e(1-t)+b_{j,I}(1-e)t\big]\\
    &+u_J E_j
     \begin{cases}
       \rho\, t(1-t), & J=\varnothing,\\
       -h_{j,J}\min(t,1-t),&J\ne\varnothing,
     \end{cases}
\end{aligned}
\end{equation}
with $\rho>0$ and nonnegative $a_{j,I},b_{j,I},h_{j,J}$. For nonempty $I$ write $A_I=\log(W/w_I)$.

\begin{example}\label[example]{ex:two}
For two primes take $I=\{1,2\}$ and $m=u_I$, with all other multiplicities equal to one. This gives the regular representation with $m-1$ additional trivial summands. Each row with $i_2\ne0$ consists of $p_2-1$ copies of the regular representation of $A_1$. The bottom row contains one copy with $m-1$ additional trivial summands, as does the leftmost column for $A_2$.

The fixed space corresponds to $S_0=\{(0,0)\}$. In \Cref{fig:fibre} only the bottom row $\mathfrak F_1$ and leftmost column $\mathfrak F_2$ meet both $S_0$ and $S_0^c$. By unimodularity the other terms in \eqref{eq:sum} vanish.

\begin{figure}[!ht]
  \centering
  \includegraphics[width=.94\linewidth]{multiplicity-fibres.pdf}
  \caption{The subsets $S_0$ (left) and $S_0^c$ (right) in \Cref{ex:two} are marked by shading and dots. Each cell gives the multiplicity of one rational isotypic component. The pair $(e,t)$ above each panel applies to both bracketed fibres. All multiplicities except $m$ are one in this example.}
  \label{fig:fibre}
\end{figure}

Since $\dim Y_{\mathfrak F_j}=1$ for $j\in I$, \eqref{eq:local} gives $\mathcal H_\Lambda(S)\ge c\log(W/c)$ in the two cases if
\[
\begin{aligned}
 S_0  &\quad (e,t)=(1,0), &\quad m\sum_{j\in I}a_{j,I}&\ge m\log\frac Wm,\\
 S_0^c&\quad (e,t)=(0,1), &\quad m\sum_{j\in I}b_{j,I}&\ge m\ge (W-m)\log\frac W{W-m}.
\end{aligned}
\]
Dividing by $m=w_I$ gives the lower bounds $A_I=\log(W/m)$ and $1$ for the two sums, respectively.
\end{example}

\begin{lemma}\label[lemma]{lem:product}
Suppose each $W_{j,J}$ carries an $A_j$-invariant unimodular lattice $\mathfrak L_{j,J}$ in a metric obtained by rescaling lengths separately on the individual copies of the irreducible constituents. Suppose also that
\[
 p_j^{k}R_{j,J}\subseteq\mathfrak L_{j,J}
                       \subseteq p_j^{-k}R_{j,J}.
\]
Then there is a $G$-invariant unimodular lattice $\Lambda$ commensurable with $R$ and a $G$-invariant metric for which \eqref{eq:sum} holds.
\end{lemma}

\begin{proof}
For each $j$, the decomposition~\eqref{eq:fibre} gives a $G$-invariant lattice
\[
     R^{(j)}=\bigoplus_{\mathfrak F}\mathfrak L_{j,J}\otimes Z_{\mathfrak F}
\]
which agrees with $R$ after localization at any prime other than $p_j$. By the local-global correspondence for lattices~\cite[Theorem~9.4.9]{Voi21}, there is a unique lattice $\Lambda$ commensurable with $R$ whose localization at $p_j$ is that of $R^{(j)}$ for each $j$ and whose other localizations are those of $R$. Uniqueness gives $G$-invariance.

Localization commutes with intersection with the rational subspace $V_S$. In the reference metric, $\covol_0(R\cap V_S)=1$, so the covolume of a commensurable section is its positive rational index relative to $R\cap V_S$. These indices agree locally at $p_j$ for $\Lambda$ and $R^{(j)}$, and the index for $R^{(j)}$ is a unit away from $p_j$~\cite[Lemmas~9.6.4 and~9.6.7]{Voi21}. Hence
\[
   \covol_0(\Lambda\cap V_S)=\prod_{j=1}^n\covol_0(R^{(j)}\cap V_S).
\]

On each copy the new metric scales lengths by the product of the $n$ prescribed factors. Each $V_S$ is a sum of whole copies, so the product formula persists in the new metrics. Within a fibre, expansion in a lattice basis of $Z_{\mathfrak F}$ identifies the section with the tensor product of the corresponding section of $\mathfrak L_{j,J}$ and $Z_{\mathfrak F}$. Since $Z_{\mathfrak F}$ is unimodular, the Gram determinant formula raises the local section covolume to the power $\dim Y_{\mathfrak F}$. Taking logarithms gives \eqref{eq:sum}, and the case $S=\mathcal I_n$ gives unimodularity.
\end{proof}

For fixed lines $\omega_j\in\mathcal D_j$, we compare membership in $S$ before and after replacing $\omega_j$ by zero for $j\in I$. The error terms for each nonempty $I$ involve the coefficients for $I$ and $I\cup\{j\}$ with $j\notin I$. We write
\[
 h_I=\sum_{j\notin I}h_{j,I},\qquad
 B_I=h_I+\sum_{j\notin I}\frac{w_{I\cup\{j\}}}{w_I}
                \max\{a_{j,I\cup\{j\}},b_{j,I\cup\{j\}}\}.
\]
The two subtractions in the next condition are the quantities $A_I$ and $1$ from \Cref{ex:two}.

\Needspace{13\baselineskip}
\begin{proposition}\label[proposition]{prop:section}
Suppose $W\le2w_\varnothing$ and the local lattices of \Cref{lem:product} satisfy \eqref{eq:local} on every fibre for every $S\subseteq\mathcal I_n$. Assume
\begin{equation}\label{eq:margin}
 \min\left\{\sum_{j\in I}a_{j,I}-A_I,\             \sum_{j\in I}b_{j,I}-1\right\}\ge B_I+\rho,\qquad
 \sum_{I\ne\varnothing}w_I h_I\le\tfrac14\rho w_\varnothing ,
\end{equation}
where the first inequality holds for every nonempty $I\subseteq[n]$. Then the lattice in \Cref{lem:product} satisfies, for every $S\subseteq\mathcal I_n$ of section dimension $c=\dim V_S$,
\begin{equation}\label{eq:gap}
     \mathcal H_\Lambda(S)\ge
        c\log\frac Wc+\frac{\rho}{8}\min(c,W-c).
\end{equation}
\end{proposition}

\begin{proof}
Choose independent uniform lines $\omega_j\in\mathcal D_j$ and, independently of them, a random subset $I\subseteq[n]$ with probabilities $w_I/W$. Let $f_I(\omega)$ indicate that the index obtained by replacing $\omega_j$ by zero for $j\in I$ belongs to $S$. The resulting event has probability $c/W$. We write $\E$ for the average over the lines, $\E_j$ for the average over $\omega_j$ alone, and put
\[
   t_{I,j}=\E_j f_I,\qquad v=\sum_I w_I f_I,\qquad
   g=f_\varnothing,\qquad a=\E g .
\]

For an event of probability $p$ in a finite product probability space, let $p_i$ be its conditional probability given all coordinates except the $i$th. Tensorization of entropy and the Efron--Stein inequality~\cite[\S\S3.1--3.2]{BBLM05} give
\begin{equation}\label{eq:tensor}
   \phi(p)\le\sum_i\E\phi(p_i),\qquad
   p(1-p)\le\sum_i\E[p_i(1-p_i)].
\end{equation}

Apply the first inequality to the event defined by $f_I$, taking the lines as separate coordinates and the entire subset $I$ as one further coordinate. Multiplying by $W$ gives
\begin{equation}\label{eq:entropy}
   W\phi(c/W)\le\sum_I w_I\sum_{j\notin I}\E\phi(t_{I,j})
                      +\E[v\log(W/v)] .
\end{equation}
The double sum is exactly the contribution of the first terms of \eqref{eq:local} to \eqref{eq:sum}. Indeed, for fixed $J$ and $j\notin J$, summing $\dim Y_{\mathfrak F}$ over the choices of the other nonzero entries gives $\prod_{h\notin J\cup\{j\}}E_h$, which multiplied by $u_J E_j$ is $w_J$. For the last term, fix the lines. If $g=0$, then $w_I\le v$ whenever $f_I=1$. If $g=1$, use $v\log(W/v)\le W-v$. Thus
\[
    v\log(W/v)\le\sum_{I\ne\varnothing} w_I
                 \big[A_I f_I(1-g)+(1-f_I)g\big].
\]

For $I=J\cup\{j\}$ with $j\notin J$, the terms with coefficients $a_{j,I}$ and $b_{j,I}$ contribute
\[
    w_I\E\big[a_{j,I}f_I(1-f_J)+b_{j,I}(1-f_I)f_J\big],
\]
since $f_I$ is independent of $\omega_j$. The absolute change in this contribution when $g$ replaces $f_J$ is at most $w_I\max(a_{j,I},b_{j,I})\E|f_J-g|$. For the negative terms with $J\ne\varnothing$ we use
\[
   \E\min(t_{J,j},1-t_{J,j})
       \le\min(\E f_J,1-\E f_J)
       \le\E|f_J-g|+2a(1-a).
\]
The coefficient of $\E|f_J-g|$ in these two bounds sums to $w_J B_J$ for each nonempty $J$, and $f_\varnothing=g$.

Finally the second inequality in \eqref{eq:tensor} applied to $g$ gives $\sum_j\E[t_{\varnothing,j}(1-t_{\varnothing,j})]\ge a(1-a)$. Thus the positive remainder for $J=\varnothing$ contributes at least $\rho w_\varnothing a(1-a)$. Combining \eqref{eq:entropy} and \eqref{eq:margin} now gives
\[
   \mathcal H_\Lambda(S)-W\phi(c/W)
      \ge \tfrac12\rho w_\varnothing a(1-a)+\rho\sum_I w_I\E|f_I-g|.
\]
The inequalities $|c-Wa|\le\sum_I w_I\E|f_I-g|$, $W\le2w_\varnothing$ and $\min(a,1-a)\le2a(1-a)$ give~\eqref{eq:gap}.
\end{proof}

The size of the fixed space is determined by how rapidly the multiplicities can grow. In a fibre with $j\in I$ and $J=I\setminus\{j\}$, write $u=u_J$ for the multiplicity of each nontrivial constituent and $v=u_I$ for that of the trivial one. By \eqref{eq:weights},
\[
                 \frac vu=E_j\frac{w_I}{w_J}.
\]
Write $l=|I|$. For $l=1$ we take $v=u$. For $l\ge2$ we use an integer $2\le s\le k/2$ to prescribe the sum $a_{j,I}+b_{j,I}=2s\log p_j$ in \eqref{eq:local}. In \Cref{sec:regular}, $s$ is the dimension of a quotient of $A_j$ paired with each trivial coordinate. In \Cref{sec:quotient}, each trivial coordinate corresponds to a cyclic quotient of order $p_j^s$. Both constructions allow $v/u$ up to a multiple of $p_j^{k-s}$, with different factors depending on $k$.

Heuristically, suppose $\log p_j\approx L$ and $w_I/W\approx e^{-F_lL}$, so $A_I\approx F_lL$. Ignoring the prefactors and lower order terms, each of the $l$ coefficients $a_{j,I}$ contributes about $2sL$ towards $A_I$ in \eqref{eq:margin}. The upper bound on $v/u$ requires $w_I/w_J\lesssim p_j^{-s}$. Thus
\[
              2ls\gtrsim F_l,\qquad F_l-F_{l-1}\gtrsim s .
\]
Taking equality in both suggests the recurrence
\begin{equation}\label{eq:model}
                   F_l\approx\frac{2l}{2l-1}F_{l-1}.
\end{equation}
Equal multiplicities for $\varnothing$ and the singletons give $F_1\approx k$ when $w_\varnothing\sim W$. The model then gives $F_l\asymp k\sqrt l$ and $s\asymp k/\sqrt l$. With $n\asymp k^2$, we have $s=O(1)$ throughout $n/2\le l\le n$, so rounding $s$ can change the leading term of $F_n$. Since the fixed space has dimension $w_{[n]}=u_{[n]}$, the model predicts $\log(W/u_{[n]})\approx F_nL$.

\section{Multiplicities at a single prime}\label{sec:regular}

Let $A=\F_p^k$, $P=p^k$, $E=P-1$ and $L_p=\log p$. For equal multiplicities we obtain the first case of \eqref{eq:local} from copies of $\Z^A$ by changing the metric.

In $\R^A$ with its ordinary metric we identify a set $S$ of rational constituents with its set of characters, a union of punctured lines in $\widehat A$ with or without zero. We write $V_S$ for their real subspace, $e=\mathbf1_{\{0\in S\}}$ and $t=(|S|-e)/E$. To compare the section covolume with the first term in \eqref{eq:gap}, put
\[
 D(S)=\mathcal H_{\Z^A}(S)-|S|\log(P/|S|).
\]
A set of characters forming a linear subspace gives $D(S)=0$. Indeed the corresponding functions are constant on cosets of the annihilator, and the coset indicators are an orthogonal lattice basis. To bound $D(S)$ away from zero we compare the number of characters in $S$ with the size of their span.

\begin{lemma}\label[lemma]{lem:minors}
We have $\mathcal H_{\Z^A}(S)=\mathcal H_{\Z^A}(S^c)$ and $D(S)\ge0$. For every nonempty proper subset $S$ of this form, $\mathcal H_{\Z^A}(S)\ge\log P$. For odd $p$ and nonempty $S$, put $b=|S|$ and $N=|\operatorname{span}_{\F_p}S|$. Then
\[
 D(S)\ge\log\left(1+\frac b3\left(1-\frac bN\right)\right).
\]
\end{lemma}

\begin{proof}
The symmetry follows from McMullen's theorem~\cite[Theorem~1]{McM84} for the complementary orthogonal rational subspaces $V_S$ and $V_{S^c}$.

For $S=\varnothing$ we have $D(S)=0$. Suppose $b=|S|>0$ and let the columns of $C$ be a basis of $\Z^A\cap V_S$. The rows $v_x$ of $Q=C(C^\T C)^{-1/2}$ satisfy
\[
       \sum_{x\in A}v_xv_x^\T=I_b,\qquad |v_x|^2=b/P=:\theta ,
\]
where rows are regarded as vectors in $\R^b$. Indeed $QQ^\T$ is the projection onto $V_S$ and has constant diagonal by translation invariance. For any basis of rows indexed by $I$,
\begin{equation}\label{eq:minor}
 \theta^b e^{-D(S)}\le
    \det(\langle v_x,v_y\rangle)_{x,y\in I}
      =\frac{\det(C_I)^2}{\det(C^\T C)}\le\theta^b .
\end{equation}
Integrality gives the first inequality and Hadamard's inequality the second. In particular, $D(S)\ge0$. For $r=\min(b,P-b)\ge1$, symmetry gives $\mathcal H_{\Z^A}(S)\ge r\log(P/r)\ge\log P$, since $(P/r)^{r-1}\ge2^{r-1}\ge r$.

For the last assertion we normalize the rows to unit vectors $u_x=v_x/\sqrt\theta$. Two rows coincide precisely when all characters in $S$ agree at the two indices, since these characters span the complex column space. The classes of equal rows are therefore the cosets of the annihilator of $S$. There are $N$ distinct rows, each repeated $P/N$ times. No two are opposite, since $-1$ is not a $p$th root of unity. Writing $\mathcal U$ for the set of distinct rows, we have
\[
 \sum_{u\in\mathcal U}uu^\T=\frac Nb I_b.
\]

Among the bases contained in $\mathcal U$ choose one with smallest Gram determinant. Let $B$ have these vectors as columns and put $G_B=B^\T B$. If $c=B^{-1}u$ for $u\in\mathcal U$, replacing column $i$ of $B$ by $u$ multiplies the Gram determinant by $c_i^2$. Thus every nonzero $c_i$ has modulus at least one. A vector outside the basis has at least two nonzero coefficients, since all vectors have unit length and no two are opposite. Consequently
\[
 \frac Nb\tr(G_B^{-1})
   =\sum_{u\in\mathcal U}|B^{-1}u|^2\ge b+2(N-b).
\]
Let $\lambda_i$ be the eigenvalues of $G_B$. Their sum is $b$. Taylor's theorem gives $e^y\ge1+y+y^2/3$ for $y\ge-1$, so \eqref{eq:minor} yields
\begin{align*}
 e^{D(S)}&\ge(\det G_B)^{-1}
   =\prod_i\frac{e^{\lambda_i-1}}{\lambda_i}
   \ge 1+\frac13\sum_i\frac{(\lambda_i-1)^2}{\lambda_i}\\
 &=1+\frac13\bigl(\tr(G_B^{-1})-b\bigr)
   \ge1+\frac b3\left(1-\frac bN\right).\qedhere
\end{align*}
\end{proof}

The lattice $Z_0$ of integral functions on $A$ of sum zero has covolume $\sqrt P$ by \Cref{lem:minors}, since the integral constants have this covolume. Multiplying lengths on $Z_0$ by $p^{-k/(2E)}$ gives a unimodular lattice $\Lambda_k^-$. For $\gamma\in\R$, the lattice $\Lambda_{k,\gamma}$ obtained from $\Z^A$ by multiplying lengths by $p^{\gamma/2}$ on the constants and by $p^{-\gamma/(2E)}$ on their orthogonal complement is also unimodular. The two changes of metric give
\[
 \mathcal H_{\Lambda_k^-}(S)=\mathcal H_{\Z^A}(S)-kL_p t\quad(0\notin S),\qquad
 \mathcal H_{\Lambda_{k,\gamma}}(S)=\mathcal H_{\Z^A}(S)+\gamma L_p(e-t).
\]

\Needspace{14\baselineskip}
\begin{lemma}\label[lemma]{lem:metric}
For every $k\ge1$ and $0\le\eta\le1/4$ we have $\mathcal H_{\Lambda_k^-}(S)\ge0$ if $0\notin S$, and
\begin{equation}\label{eq:short}
 \mathcal H_{\Lambda_{k,k-\eta}}(S)\ge L_p\big[(2k-\eta)e(1-t)+\eta(1-e)t\big].
\end{equation}
For $p$ sufficiently large and $16\le k\le p^{2/3}$,
\begin{align}
 \mathcal H_{\Lambda_k^-}(S)&\ge E\phi(t) \qquad(0\notin S),\label{eq:minus}\\
 \mathcal H_{\Lambda_{k,k-1/2}}(S)&\ge E\phi(t)+L_p\left[
 (k+\tfrac14)e(1-t)+\tfrac14(1-e)t+\tfrac18t(1-t)\right].\label{eq:regular}
\end{align}
\end{lemma}

\begin{proof}
The metric identities and \Cref{lem:minors} give the nonnegativity assertion and \eqref{eq:short} immediately, including equality in \eqref{eq:short} for $S=\varnothing$ and $S=\widehat A$. For the stronger bounds it suffices to show
\[
 \mathcal H_{\Z^A}(S)-E\phi(t)\ge
 \begin{cases}
     kL_pt,&e=0,\\
     \tfrac78 L_p(1-t),&e=1 .
 \end{cases}
\]
Write $a=Et$ and $b=a+e$. By concavity, $b\log(P/b)=P\phi(b/P)\ge E\phi(t)$. The empty and full sets give equality in the respective bounds.

Suppose $0<b\le P/p$. If $e=0$, then $N\ge b+1$ since the span contains zero. Hence \Cref{lem:minors} gives $D(S)\ge\log(7/6)$, whereas $kL_pt\le 2kL_p/p=o(1)$. If $e=1$, convexity of $x\log x$ gives
\[
 b\log(P/b)-a\log(E/a)\ge\log(P/b)-1\ge L_p-1.
\]

If $P/p<b\le 2P/3$, then $S$ spans the dual space. By \Cref{lem:minors},
\[
 D(S)\ge\log(1+b/9)\ge(k-1)L_p-\log 9\ge\tfrac34 kL_p
\]
for large $p$. This suffices since $t\le3/4$ and $k\ge16$.

Finally suppose $2P/3<b<P$ and put $r=P-b$. If $S^c=\{0\}$, then $t=1$ and $\mathcal H_{\Z^A}(S)=\log P$. Otherwise $r\ge p-1$ because $S^c$ contains a punctured line. By symmetry and $b\log(P/b)\le r$,
\[
 \mathcal H_{\Z^A}(S)-E\phi(t)\ge r\log(P/r)-r
   \ge(p-1)(\log 3-1)>kL_p
\]
for sufficiently large $p$, since $k\le p^{2/3}$.
\end{proof}

For unequal multiplicities we use the notation of \Cref{sec:product}, with $u$ copies of each nontrivial constituent and $v$ copies of the trivial one. The ambient space is
\[
       \mathcal V=(\R^u\otimes V_{\widehat A\setminus\{0\}})\oplus\R^v .
\]
Its reference lattice is $R_0=(\bigoplus_\lambda Z_\lambda)^u\oplus\Z^v$. We seek a unimodular $A$-invariant lattice $\mathfrak L$ between $p^kR_0$ and $p^{-k}R_0$, with length changes as in \Cref{lem:product}. When $v=u$, taking $u$ copies of $\Lambda_{k,k-1/2}$ gives \eqref{eq:regular} multiplied by $u$.

Every real-valued function on $\F_p^k$ has a unique expansion
\[
       F=c+\sum_\lambda f_\lambda\circ\xi_\lambda,\qquad
       \sum_y f_\lambda(y)=0.
\]
The constant $c$ is its mean, and $f_\lambda(y)$ is its mean on $\xi_\lambda^{-1}(y)$ minus $c$. Thus integral functions have coefficients in $p^{-k}\Z$, and integral coefficients always give integral functions. Also $\|F\|^2=p^kc^2+p^{k-1}\sum_{\lambda,y} f_\lambda(y)^2$, so the changes of metric are scalings on each copy. These observations apply to the functions factoring through any quotient of $A$, with $k$ replaced by its dimension.

\begin{proposition}\label[proposition]{prop:spread}
Suppose $p$ is sufficiently large, $16\le k\le p^{2/3}$ and $0\le\eta\le1/4$. Let $s$ be an integer with $2\le s\le k/2$. If
\[
         \frac vu\le\frac{\beta}{k}p^{k-s},\qquad
         k/u\le\beta\le1/4,
\]
then there exists a lattice as above satisfying
\begin{equation}\label{eq:unequal}
 \mathcal H_{\mathfrak L}(S)\ge uE\phi(t)
      +v L_p\big[(2s-\eta)e(1-t)+\eta(1-e)t\big]
      -C\beta uE L_p\min(t,1-t)
\end{equation}
with an absolute constant $C$.
\end{proposition}

\begin{proof}
Let $\mathcal P$ be a family of subspaces whose nonzero parts partition $\widehat A\setminus\{0\}$, with at least $p^{k-s}$ members of dimension $s$. Such a family exists by Honold, Kiermaier and Kurz~\cite[Theorem~1 and Lemma~3 in the arXiv version]{HKK18}. If $s\mid k$, a full $s$-spread has $(p^k-1)/(p^s-1)$ members. Otherwise a partial $s$-spread of size $p^{k-s}$ covers the complement of a $(k-s)$-space, which we include in $\mathcal P$.

Put $u'=\lceil v/p^{k-s}\rceil$. The hypotheses give
\[
       ku'\le kv/p^{k-s}+k\le 2\beta u\le u/2 .
\]
For $1\le i\le u'$ choose subfamilies $\mathcal P_i\subseteq\mathcal P$ of $s$-dimensional subspaces with $|\mathcal P_i|\le p^{k-s}$ and $\sum_i|\mathcal P_i|=v$. Index the trivial coordinates by the pairs $(i,\Delta)$ with $\Delta\in\mathcal P_i$.

In the $i$th copy of $V_{\widehat A\setminus\{0\}}$ for $i\le u'$, each $\Delta\in\mathcal P_i$ gives a lattice $\Lambda_{s,s-\eta}$ on the nonzero characters of $\Delta$ together with the trivial coordinate $(i,\Delta)$. We identify functions on $A/\Delta^\perp$ with their pullbacks to $A$. For $\Delta\in\mathcal P\setminus\mathcal P_i$ we use $\Lambda_{\dim\Delta}^-$ on its nonzero characters. For $i>u'$ the whole copy carries $\Lambda_k^-$. The coefficient formulas above give the required inclusions and metric for the orthogonal sum.

For $\Delta\in\mathcal P_i$, write $t_\Delta=|S\cap(\Delta\setminus\{0\})|/(p^s-1)$. By \eqref{eq:short}, the contribution for $(i,\Delta)$ is at least $L_p[(2s-\eta)e(1-t_\Delta)+\eta(1-e)t_\Delta]$. For each $i\le u'$ disjointness gives
\[
 \sum_{\Delta\in\mathcal P_i}|t_\Delta-t|
    \le\left(\frac{E}{p^s-1}+p^{k-s}\right)\min(t,1-t)
    \le3p^{k-s}\min(t,1-t).
\]
Indeed, $\sum_{\Delta\in\mathcal P_i}t_\Delta\le Et/(p^s-1)$, and the same estimate holds for $S^c$ with $t$ replaced by $1-t$. Replacing $t_\Delta$ by $t$ in the sum of the lower bounds changes it by at most $2kL_p$ times the displayed bound. By \Cref{lem:metric}, the subspaces in $\mathcal P\setminus\mathcal P_i$ contribute nonnegative terms, and the last $u-u'$ copies contribute at least $(u-u')E\phi(t)$. Since $\phi(t)\le kL_p\min(t,1-t)$ for these fractions, the total error is $O(u'kE L_p\min(t,1-t))$. Now $ku'\le2\beta u$ gives \eqref{eq:unequal}.
\end{proof}

\section{Trivial \texorpdfstring{$A$}{A}-quotients of finite-index sublattices}\label{sec:quotient}

For $2\le s\le\log k$ with $s\mid k$ and $k\mid v$, we can retain \eqref{eq:unequal} while increasing the upper bound on $v/u$ in \Cref{prop:spread} from
\[
          \beta p^{k-s}\frac1k
          \qquad\text{to}\qquad
          \beta p^{k-s}\sqrt{\frac{\log k}{k}} .
\]
Each factor multiplying $\beta p^{k-s}$ contributes its negative logarithm divided by $L$ to the lower bound for $F_l-F_{l-1}$. With the parameters of \Cref{sec:mult} these contributions satisfy
\[
       \frac{\log k}{L}\longrightarrow\frac12,\qquad
       \frac{\log(k/\log k)}{2L}\longrightarrow\frac14 .
\]
The second bound applies to $n-o(n)$ of the indices $l$ in \Cref{sec:mult}.

The two extreme sections in \Cref{ex:two} suggest how to obtain the coefficients in \eqref{eq:unequal}. We need an index $p^{sv}$ between the projection onto the nontrivial summand and the section in that summand. A direct sum of $v$ cyclic quotients of order $p^s$ gives precisely this index.

Let $Z_*$ be an $A$-stable sublattice of finite index in $Z_0^u$ and $\psi:Z_*\to(\Z/p^s\Z)^v$ a surjective $\Z[A]$-module homomorphism, with trivial $A$-action on the target. Then
\begin{equation}\label{eq:graph}
 \mathfrak L=\{(x,y)\in Z_*\times p^{-s}\Z^v:
                     p^sy\bmod p^s=\psi(x)\}
\end{equation}
is $A$-invariant. Writing $\operatorname{pr}_1$ for projection onto the first summand, we have
\[
 \operatorname{pr}_1\mathfrak L=Z_*,
 \qquad \mathfrak L\cap(Z_*\times\{0\})=(\ker\psi)\times\{0\}.
\]
Thus $2\log[Z_*:\ker\psi]=2svL_p$, the sum of the two coefficients involving $v$ in \eqref{eq:unequal}.

\begin{proposition}\label[proposition]{prop:ideal}
Suppose $p$ and $k$ are sufficiently large, $k\le p^{2/3}$ and $k\mid v$. Let $s\mid k$ with $2\le s\le\log k$. For $0\le\eta\le1/4$ the conclusion of \Cref{prop:spread} holds if
\[
       \frac vu\le\beta\sqrt{\frac{\log k}k}\,p^{k-s},
                 \qquad k/u\le\beta\le1/4 .
\]
\end{proposition}

Put $\alpha=\sqrt{\log k/k}$ and identify $A$ with the additive group of $\F_P$. For $c\in\F_P^\times$ the map $f(x)\mapsto f(c^{-1}x)$ permutes the coordinates. Under the trace pairing $x\mapsto\operatorname{Tr}_{\F_P/\F_p}(bx)$, the induced action on the dual sends $b$ to $b/c$. In particular $\F_P^\times$ acts transitively on the dual lines. We need this symmetry both for the domain of the quotient map and for its kernel.

\begin{lemma}\label[lemma]{lem:quotient}
Let $k$ be sufficiently large and let $s\mid k$ with $2\le s\le\log k$. There are an $A$-stable lattice $\mathcal J$ and a surjective $\Z[A]$-module homomorphism to a trivial $A$-module
\[
  p^k Z_0^k\subseteq\mathcal J\subseteq Z_0^k,\qquad
  \psi_0:\mathcal J\longrightarrow\big((\Z/p^s\Z)^k\big)^{m_0}
\]
such that
\[
   m_0\ge\tfrac12\alpha p^{k-s},\qquad
   \log_p[Z_0^k:\mathcal J]\le C_0 kE .
\]
The kernel contains $p^kZ_0^k$. The group $\F_P^\times$ preserves $\mathcal J$ and the kernel obtained by retaining any subset of the $m_0$ factors of $\psi_0$.
\end{lemma}

Suppose the ambient space of a lattice $\Gamma$ is an orthogonal direct sum of rational subspaces permuted transitively by isometries preserving $\Gamma$. For their index set $X$ and every $S\subseteq X$,
\begin{equation}\label{eq:transitive}
         \mathcal H_\Gamma(S)\ge \frac{|S|}{|X|}\mathcal H_\Gamma(X).
\end{equation}
Indeed, the section lattices $L_S=\Gamma\cap V_S$ are primitive in $\Gamma$. We have $L_S\cap L_T=L_{S\cap T}$, and $L_S+L_T$ has finite index in $L_{S\cup T}$. Stuhler's determinant inequality~\cite[Lemma~2.4]{RSD22} therefore gives
\[
 \mathcal H_\Gamma(S\cap T)+\mathcal H_\Gamma(S\cup T)
     \le \mathcal H_\Gamma(S)+\mathcal H_\Gamma(T).
\]
For nonempty $S$, its orbit $\mathcal O(S)$ gives a fractional partition of $X$ with weight $|X|/(|S|\,|\mathcal O(S)|)$ on each translate, by transitivity. Since $\mathcal H_\Gamma(\varnothing)=0$ and all translates have the same value, fractional subadditivity~\cite[Corollary~IX in the arXiv version]{MT10} gives \eqref{eq:transitive}.

\begin{proof}[Proof of \Cref{prop:ideal}]
We apply \Cref{lem:quotient} to $a=\lceil v/(km_0)\rceil$ disjoint groups of $k$ copies of $Z_0$. This is possible since $ka/u\le2\beta+k/u\le3\beta$. Replace each group by $\mathcal J$ to form $Z_*$ and retain $v/k$ factors of the quotient maps, extending by zero on the unchanged copies. This gives the surjection $\psi$ of \eqref{eq:graph}. Write
\[
          D=\log_p[Z_0^u:Z_*]\le C_0kaE,\qquad z=2s-\eta .
\]
The lattice \eqref{eq:graph} lies between $p^kR_0$ and $p^{-k}R_0$, by the description of integral functions and the kernel assertion of \Cref{lem:quotient}.

In the metric of $(\Lambda_k^-)^u$ on the first summand and the standard metric on the second, the covolume is $p^D$ since projection onto $Z_*$ has kernel $\Z^v$. We multiply lengths in the respective summands by
\[
              p^{-(2D+zv)/(2uE)},\qquad p^{z/2}.
\]
This makes the covolume one.

In the metric of $(\Lambda_k^-)^u$ let $\Gamma_1=Z_*$ and $\Gamma_0=\ker\psi$. Let $X$ be the set of dual lines and $S'=\{\lambda\in X:\lambda\setminus\{0\}\subseteq S\}$, so $|S'|/|X|=t$. If $0\in S$, the section projects onto the section of $\Gamma_1$ with kernel $\Z^v$. Otherwise it is the section of $\Gamma_0$ in the first summand. Since $\mathcal H_{\Gamma_1}(X)=2DL_p$ and $\mathcal H_{\Gamma_0}(X)=2(D+sv)L_p$, the new metric gives
\[
  \mathcal H_{\mathfrak L}(S)=\mathcal H_{\Gamma_e}(S')-t\mathcal H_{\Gamma_e}(X)
                  +vL_p\big[ze(1-t)+\eta(1-e)t\big].
\]
For $t\le1/2$ both lattices are contained in $Z_0^u$, so $\mathcal H_{\Gamma_e}(S')\ge uE\phi(t)$ by \eqref{eq:minus}. Also $D+sv=O(\beta uE)$ by the bounds for $ka$ and $v/u$.

For $t>1/2$ the $u-ka$ unchanged copies contribute at least $(u-ka)E\phi(t)$ to the difference $\mathcal H_{\Gamma_e}(S')-t\mathcal H_{\Gamma_e}(X)$. On the other copies this difference is nonnegative by \eqref{eq:transitive}. Indeed $\F_P^\times$ preserves both lattices on these copies and permutes the dual lines transitively. Since $kaE\phi(t)\le kaE(1-t)$, the two cases give \eqref{eq:unequal}.
\end{proof}

To construct the quotient in \Cref{lem:quotient}, let $r_a$ be the sum of the base-$p$ digits of $a$ divided by $p-1$, for $0\le a<P$. In base-$p$ addition each carry lowers the digit sum by $p-1$. We need many indices with $r_a\le\theta_0$ to obtain enough factors of the quotient. The upper bound for $\log_p[Z_0^k:\mathcal J]$ involves the sum of $\max(0,\lceil\theta_0+s-r_a\rceil)$ over $1\le a<P$.

\begin{lemma}\label[lemma]{lem:quantile}
For $k$ sufficiently large there is a $\theta_0\le k/2+1$ such that
\[
 \#\{a:r_a\le\theta_0\}\ge\alpha P,\qquad
      \frac1P\sum_{a=0}^{P-1}(\theta_0+\log k+2-r_a)_+=O(1).
\]
\end{lemma}

\begin{proof}
Let $a$ be uniform on $\{0,\ldots,P-1\}$, and let $\tau^2=k(p+1)/(12(p-1))$ be the variance of $r_a$. Write $\overline\Phi$ for the standard normal upper tail. The $k$ digits divided by $p-1$ are independent and identically distributed in $[0,1]$, each with variance at least $1/12$. After centring and division by $\tau$, their third absolute moments sum to $O(k^{-1/2})$. The nonuniform Berry--Esseen inequality of Nagaev (see Chen and Shao~\cite[\S2.2]{CS04}) gives, uniformly in $p$ and $u\ge0$,
\[
 \Prob(r_a\le k/2-\tau u)=\overline\Phi(u)
    +O\left(\frac{1}{\sqrt k(1+u^3)}\right).
\]
Choose $x$ by $\overline\Phi(x)=2\alpha$ and put $\theta_0=k/2-\tau x-\log k-2$. By the normal tail asymptotic, $x\sim\sqrt{\log k}$ and $\overline\Phi(x+(\log k+2)/\tau)\sim2\alpha$, since $x(\log k+2)/\tau=o(1)$. The error above is $o(\alpha)$, so $\Prob(r_a\le\theta_0)\ge\alpha$ for large $k$.

Integrating this estimate and using $\overline\Phi(x+v)\le e^{-xv}\overline\Phi(x)$ for $v\ge0$, we obtain
\[
 \E(\theta_0+\log k+2-r_a)_+
   =\tau\int_x^\infty\Prob(r_a\le k/2-\tau u)\,du
   \le\frac{\tau\overline\Phi(x)}{x}+O(1)=O(1).\qedhere
\]
\end{proof}

\begin{proof}[Proof of \Cref{lem:quotient}]
Let $\mathcal O$ be the ring of integers in the unramified extension of $\Q_p$ of degree $k$. Then $\mathfrak R=\mathcal O/p^k\mathcal O$ is free of rank $k$ over $\Z/p^k\Z$, with residue field $\F_P$. Write $[x]$ for the Teichm\"uller lift of $x\in\F_P^\times$ in $\mathfrak R$.

The augmentation ideal $\fm$ of $\mathfrak R[A]$ is the kernel of the sum of coefficients in the group basis $(\delta_x)_{x\in A}$. A basis of $\mathfrak R$ over $\Z/p^k\Z$ identifies $\fm$ with $(Z_0/p^kZ_0)^k$. We seek an ideal $\mathfrak j\subseteq\fm$ for which $\mathfrak j/\fm\mathfrak j$ surjects onto $(\mathfrak R/p^s\mathfrak R)^{m_0}$.

Taking $x\mapsto[x]^{p^i}$ as the fundamental characters and extending scalars via the Teichm\"uller lifts, we obtain Raynaud's basis~\cite[p.~250]{Ray74} of $\fm$,
\[
  M_a=\sum_{x\in\F_P^\times}[x]^{-a}(\delta_x-\delta_0),
            \qquad 1\le a\le P-1 .
\]
Multiplication by $z\in\F_P^\times$ on $A$ acts on $M_a$ by $[z]^a$, with $a=P-1$ indexing the trivial character. Write $Y_i=M_{p^i}$ for $0\le i<k$, with subscripts read modulo $k$. For the base-$p$ expansion $a=\sum_{i=0}^{k-1}a_ip^i$, Raynaud's formulas~\cite[(11), (11~bis), (12~bis) and Proposition~1.3.1]{Ray74} give
\[
 M_a\in\mathfrak R^\times\prod_{i=0}^{k-1}Y_i^{a_i},
 \qquad Y_i^p\in p\,\mathfrak R^\times Y_{i+1}.
\]
Each cyclic carry contributes a factor of $p$ and lowers the normalized digit sum by one. The final digit vector is nonzero, so
\begin{equation}\label{eq:carry}
       M_a M_b\in p^{r_a+r_b-r_c}\mathfrak R M_c,\qquad
       c\equiv a+b\pmod{P-1},\qquad 1\le c\le P-1 .
\end{equation}

Among the positive indices with $r_a\le\theta_0$ from \Cref{lem:quantile}, choose those in a most frequent residue class modulo $p^s-1$. Call this set $U$. Then
\[
           |U|\ge\frac{\alpha P-1}{p^s-1}\ge \tfrac12\alpha p^{k-s}.
\]
For $t\ge0$ put
\[
 \mathcal F_t=\bigoplus_{b=1}^{P-1}
      p^{\max(0,\lceil t-r_b\rceil)}\mathfrak R M_b .
\]
By \eqref{eq:carry}, $\mathcal F_x\mathcal F_y\subseteq\mathcal F_{x+y}$. Since $\mathcal F_0=\fm$ and $\mathfrak R[A]=\mathfrak R\delta_0\oplus\fm$, each $\mathcal F_t$ is an ideal. Set $\mathfrak b=\mathcal F_{\theta_0+s}$. For $a\in U$ put $n_a=\lceil\theta_0-r_a\rceil$ and let $\mathfrak j$ be the ideal generated by $\mathfrak b$ and the $p^{n_a}M_a$. Then $\mathfrak j\subseteq\mathcal F_{\theta_0}$ and $0\le n_a<n_a+s<k$ for large $k$. Projection onto the coordinates in $U$ gives a surjection
\[
 \mathfrak j/\mathfrak b\twoheadrightarrow
 \bigoplus_{a\in U}p^{n_a}\mathfrak R/p^{n_a+s}\mathfrak R
       \simeq(\mathfrak R/p^s\mathfrak R)^U ,
\]
where the isomorphism follows from freeness over $\Z/p^k\Z$.

To see that this projection kills $\fm\mathfrak j$, it suffices modulo $\mathfrak b$ to consider $M_b p^{n_a}M_a$ with $a\in U$. A contribution to a coordinate $c\in U$ requires $a+b\equiv c\pmod{P-1}$. As $s\mid k$ and $a,c$ lie in the same residue class modulo $p^s-1$, we have $p^s-1\mid b$. Every positive multiple of $p^s-1$ has base-$p$ digit sum at least $s(p-1)$ by Clokie et al.~\cite[Corollary~7]{CLMSW20}. Thus $r_b\ge s$, so $M_b\in\mathcal F_s$ and the product belongs to $\mathfrak b$.

Let $\mathcal J$ be the inverse image of $\mathfrak j$ under reduction $Z_0^k\to\fm$. Composing $\mathcal J\to\mathfrak j/\mathfrak b$ with the projection above gives $\psi_0$ with $m_0=|U|$ and $p^k Z_0^k\subseteq\ker\psi_0$. Since $(\delta_x-\delta_0)\mathfrak j\subseteq\fm\mathfrak j$, every translation acts trivially on $(\mathfrak R/p^s\mathfrak R)^U$. Each $z\in\F_P^\times$ sends $M_a$ to $[z]^aM_a$, so it preserves $\mathfrak j$ and the kernel of the projection onto any subset of the coordinates in $U$. The same invariance holds for their inverse images in $Z_0^k$. Finally \Cref{lem:quantile} gives
\[
 \log_p[Z_0^k:\mathcal J]\le\log_p|\fm/\mathfrak b|
 =k\sum_{b=1}^{P-1}\max(0,\lceil\theta_0+s-r_b\rceil)=O(kE).\qedhere
\]
\end{proof}

\section{Multiplicities and the lattice construction}\label{sec:mult}

We first choose the orders of the factors so that $\log(d/M)=o(R_d)$. We then choose integral multiplicities that satisfy \eqref{eq:margin} and give a dimension within $k$ of $d$. With $T,H,R_d$ as in the introduction, put
\[
 x_*=(2\pi/91)^{1/3},\qquad
 X=C_X R_d\log H,\qquad \upsilon=1/\log H ,
\]
where $C_X$ is a sufficiently large absolute constant. The choice of $x_*$ will be explained in \Cref{sec:density}.

\Needspace{15\baselineskip}
\begin{lemma}\label[lemma]{lem:primes}
For every sufficiently large integer $d$ there is an $L=\log X+O(1)$ with the following property. With this $L$ put
\[
 \begin{gathered}
 B_0=(T/L)^{1/3},\quad K=B_0/x_*,\quad Q=e^{KL},\quad L_+=L+\upsilon,\\
 h=\lfloor L/100\rfloor,\quad N=\operatorname{lcm}(1,\ldots,h),\qquad
 k=N\left\lfloor\frac{KL}{NL_+}\right\rfloor .
 \end{gathered}
\]
There are distinct primes $p_1,\ldots,p_n$ such that, with $L_j=\log p_j$, $E_j=p_j^k-1$ and $M=\prod_{j=1}^n p_j^k$,
\begin{equation}\label{eq:primes}
\begin{gathered}
 L\le L_j\le L_+,\qquad KL-K\le\log E_j\le kL_j\le KL,\\
 T-11KL\le\log M\le T-10KL,\qquad
 n=x_* B_0^2(1+O(1/L)).
\end{gathered}
\end{equation}
Moreover $k\le K$, $k\sim K$, $16\le k\le p_j^{2/3}$ and $h\le\log k$.
\end{lemma}

\begin{proof}
The estimates of Rosser and Schoenfeld~\cite[(3.8), (3.35)]{RS62} give
\[
 \#\{p\text{ prime}:X\le p\le16X\}\gg X/\log X,\qquad
 \log\operatorname{lcm}(1,\ldots,h)=\sum_{p^a\le h}\log p<2h ,
\]
where the sum is over prime powers with $a\ge1$. Partitioning $[\log X,\log(16X)]$ into $O(1/\upsilon)$ intervals of length at most $\upsilon$ gives an interval $[L,L+\upsilon]$ containing $\gg \upsilon X/\log X$ logarithms of primes. Since $\upsilon X=C_X R_d$, this number exceeds $10(T/L)^{2/3}$ for $C_X$ sufficiently large. In particular
\begin{equation}\label{eq:L}
 L=\tfrac23H+\tfrac13\log H+\log\log H+O(1).
\end{equation}
The choice $h=\lfloor L/100\rfloor$ gives $N<e^{2h}$ and hence $NL=o(K)$. Rounding $KL/L_+$ down to a multiple of $N$ thus gives $k\le K$, $k\sim K$ and, for every prime in the interval,
\[
 KL-K\le KL-K\upsilon-NL-1\le kL-1\le\log E_j\le kL_j\le KL .
\]
The other bounds on $k$ follow from \eqref{eq:L}.

In any ordering of these primes, the longest initial segment with $\log M\le T-10KL$ leaves a difference of at most $KL$ from this threshold. Indeed each summand of $\log M$ is $KL+O(K)$ and the available primes have total contribution greater than $T$. Thus $n=(T+O(KL))/(KL+O(K))=x_*B_0^2(1+O(1/L))$.
\end{proof}

\begin{proposition}\label[proposition]{prop:blocks}
There are multiplicities $u_I$ divisible by $k$ with $\min_I u_I\ge Q^9/2$ such that $G=\prod_{j=1}^n\F_{p_j}^k$ preserves a unimodular lattice $\Lambda_*$ in the representation of \Cref{sec:product}. With $F_n$ as defined in \Cref{sec:exponents}, its dimension $W$ satisfies
\[
 W=d_0:=k\lfloor d/k\rfloor,\qquad
 \log\frac W{u_{[n]}}=F_nL+o(1).
\]
For every $S\subseteq\mathcal I_n$ and $c=\dim V_S$,
\begin{equation}\label{eq:blocks}
 \mathcal H_{\Lambda_*}(S)\ge
 c\log\frac Wc+\frac{L}{64Q}\min\{c,W-c\}.
\end{equation}
\end{proposition}

\subsection{The exponents}\label{sec:exponents}

Put
\[
   b_*=\lceil K^2/h^2\rceil,\qquad
   \lambda_*=\frac{\log(K/\log K)}{2L}.
\]
Then $b_*/n\asymp L^{-2}$ and $\lambda_*\to1/4$. The partial spreads of \Cref{prop:spread} suffice for $2\le l\le b_*$. For $b_*<l\le n$ we use the larger multiplicity ratios of \Cref{prop:ideal}.

Write $\bar F_l=F_l/l$ and $\mathsf a_l=F_l-F_{l-1}$ for $l\ge2$. Let $\epsilon\in(0,1/4]$ be an absolute constant to be chosen in the proof of \Cref{prop:blocks}.

For $l=1$ take $F_1=K$, $\delta_1=1/8$. The recurrence obtained by taking equality in \eqref{eq:model} has solution $KP_l$, where
\[
 P_l=\prod_{i=2}^l\frac{2i}{2i-1}
    =\frac{4^l}{2\binom{2l}l}
    =\frac{\sqrt{\pi l}}2(1+O(1/l)).
\]
Since $P_l$ grows like $\sqrt l$, adding a term of order $l$ changes $\bar F_{b_*}$ by only $O(1)$ compared with its main term of order $h$. For $2\le l\le b_*$ we take
\begin{equation}\label{eq:early}
\begin{aligned}
 F_l&=(K+3K/L)P_l+16l,\qquad
 &s_{l,j}&=\left\lceil\frac{(\bar F_l+1)L}{2L_j}\right\rceil,\\
 \delta_l&=1/8,
 &\beta_l&=\exp\big(-4L-2K\mathbf1_{\{l=2\}}\big).
\end{aligned}
\end{equation}
The linear term leaves room for rounding $s_{l,j}$. The change to the coefficient of $P_l$ allows a smaller $\beta_2$ to offset the variation in the orders of the groups.

For $l>b_*$ a bounded error at every step could affect the leading constant, so we keep the rounding explicit. Write $\xi_l=\bar F_l+10/L$ starting at $l=b_*$ and define successively
\begin{equation}\label{eq:late}
\begin{aligned}
 s_{l,j}=s_l&=\lceil\xi_{l-1}/2\rceil,
   &\delta_l&=\tfrac1{16}\min(1,2s_l-\bar F_{l-1}),\\
 \beta_l&=\epsilon\,\frac{l-1}n\delta_{l-1},
   &F_l&=F_{l-1}+s_lL_+/L+\lambda_*+\frac{\log(4/\beta_l)}L .
\end{aligned}
\end{equation}
Since $k\le K$, the factor $e^{-\lambda_* L}=\sqrt{\log K/K}$ is admissible in \Cref{prop:ideal}.

\begin{lemma}\label[lemma]{lem:rec}
For $2\le l\le n$ we have
\begin{equation}\label{eq:room}
 2\le s_{l,j}\le k/2,\qquad
 \frac1{2L}\le\delta_l\le\frac18,\qquad
 \frac{2s_{l,j} L_j}L\ge\bar F_l+5\delta_l,\qquad
 \mathsf a_l\le(\tfrac13+o(1))K .
\end{equation}
For $l>b_*$ we also have $s_l\le h$, $s_l\mid k$, $\mathsf a_l=s_l+\lambda_*+o(1)$ and
\begin{equation}\label{eq:coarse}
 3<\bar F_l\asymp K/\sqrt l,\qquad
       s_l/5\le l(\xi_{l-1}-\xi_l)\le 2s_l .
\end{equation}
\end{lemma}

\begin{proof}
In \eqref{eq:early} we have the exact identity
\begin{equation}\label{eq:slack}
 \mathsf a_l-\tfrac12\bar F_l=
 \begin{cases}24+3K/L,& l=2,\\8,& 3\le l\le b_* .\end{cases}
\end{equation}
Indeed $P_l-P_{l-1}=P_l/(2l)$, and at $l=2$ we use $F_1=K$ and $F_2=\tfrac43(K+3K/L)+32$. Since $P_l/l$ decreases, $\bar F_l$ decreases from $(2/3+o(1))K$ at $l=2$ to $(\sqrt\pi/2)h+O(1)$ at $b_*$. This proves \eqref{eq:room} in the first range by $k\sim K$ and $3K/L=o(K)$.

For the second range, $\mathsf a_l\ge\bar F_{l-1}/2$ gives
\[
 \bar F_l\ge(1-1/(2l))\bar F_{l-1}
         \ge\sqrt{(l-1)/l}\,\bar F_{l-1}.
\]
Consequently $\bar F_l\ge(\sqrt\pi/2-o(1))K/\sqrt l\ge\sqrt\pi/(2x_*^{3/2})-o(1)>3$. Also $2s_l-\bar F_{l-1}\ge10/L$, so $\delta_l\ge1/(2L)$ and $\beta_l\ge\epsilon b_*/(2nL)$. In particular $\log(4/\beta_l)=O(\log L)$.

Starting from $\xi_{b_*}<2h$, suppose $\xi_{l-1}\le2h$. Then $2\le s_l\le h$ and
\[
 \mathsf a_l=s_l+\lambda_*+O((h\upsilon+\log L)/L)=s_l+\tfrac14+o(1).
\]
The difference $l(\xi_{l-1}-\xi_l)=\bar F_{l-1}-\mathsf a_l$ lies between $s_l/5$ and $2s_l$. Indeed $2s_l-2<\xi_{l-1}\le2s_l$, and for $s_l=2$ we use $\bar F_{l-1}>3$. Thus $\xi_l$ decreases, closing the induction and giving \eqref{eq:room} by the definition of $\delta_l$. Since $s_l\le h$, the definition of $N$ gives $s_l\mid N\mid k$.

Finally, $s_l=\lceil\bar F_{l-1}/2+5/L\rceil$ gives $\mathsf a_l\le\bar F_{l-1}/2+2$ for $l>b_*$. Hence
\[
 \bar F_l-4\le\left(1-\frac1{2l}\right)(\bar F_{l-1}-4).
\]
Iterating from $\bar F_{b_*}=O(h)$ gives $\bar F_l\le4+O(h\sqrt{b_*/l})=O(K/\sqrt l)$, since $b_*\asymp K^2/h^2$ and $l\le n\asymp K^2$. This proves \eqref{eq:coarse}.
\end{proof}

\subsection{Integral multiplicities}

Rounding each multiplicity down to a multiple of $k$ leaves a remainder divisible by $k$ since $k\mid d_0$. We distribute it along $I_l=\{1,\ldots,l\}$, starting at $l=2$ to preserve equality at $\varnothing$ and the singletons. Increasing $u_{I_l}$ by $k$ adds $km_{I_l}$ dimensions. These increments decrease by successive factors $E_{l+1}$ and end at $k$.

For the ratios $u_I/u_\varnothing$ we use the targets $x_I$ with weights $m_I$ from \eqref{eq:weights},
\[
 x_I=\begin{cases}
  1,& |I|\le1,\\
  e^{-F_l L}\displaystyle\prod_{j\in I}E_j,& |I|=l\ge2,
 \end{cases}
 \qquad W_{\R}=\sum_{I\subseteq[n]}x_I m_I .
\]
For $I=\{j_1,\ldots,j_l\}$ with $l\ge2$, the identity $F_1=K$ gives
\[
 x_I=\frac{E_{j_1}}Q\prod_{r=2}^l
               \bigl(E_{j_r}e^{-\mathsf a_r L}\bigr).
\]
The first factor is at least $e^{-K}=Q^{-o(1)}$, and each factor in the product is at least $Q^{2/3-o(1)}$ by \eqref{eq:primes} and \eqref{eq:room}. Thus $x_I\ge Q^{(l-1)/2}$.

Relative to $m_\varnothing$, the terms of $W_{\R}$ for singletons sum to $\sum_j1/E_j\le ne^K/Q=o(1)$. For $|I|=l\ge2$ the corresponding sum is $\binom nl e^{-F_lL}$. This is at most $n^2 Q^{-4/3}$ for $l=2$. For $l\ge3$ we have $\mathsf a_l\ge2$, so the ratio to the preceding sum is at most $ne^{-\mathsf a_l L}\le nX^{-2}=o(1)$. Since $m_\varnothing/M=\prod_j(1-p_j^{-k})=1-o(1)$, we have $W_{\R}\sim m_\varnothing\sim M$.

The scale $V=d_0/W_{\R}$ satisfies $V\ge Q^9$ by \eqref{eq:primes}, since $d/M\ge Q^{10}$ and $d_0\sim d$. The initial multiplicities $u_I^{(0)}=k\lfloor Vx_I/k\rfloor$ leave a remainder
\[
 r_1=d_0-\sum_I u_I^{(0)}m_I,\qquad 0\le r_1<k\sum_I m_I=kM .
\]
For $2\le l\le n$ the correction at $I_l$ and the new remainder are
\[
 c_l=k\left\lfloor\frac{r_{l-1}}{km_{I_l}}\right\rfloor,\qquad
 r_l=r_{l-1}-c_lm_{I_l},\qquad 0\le r_l<km_{I_l}.
\]
Each $r_l$ is divisible by $k$, so $m_{[n]}=1$ gives $r_n=0$. The corrected multiplicities are $u_{I_l}=u_{I_l}^{(0)}+c_l$ on this chain and $u_I=u_I^{(0)}$ elsewhere.

The first correction satisfies $c_2\le kM/m_{I_2}=(1+o(1))kE_1E_2=O(kQ^2)$. For $l\ge3$ we have $c_l<km_{I_{l-1}}/m_{I_l}=kE_l\le kQ$. Since $k=Q^{o(1)}$, $x_I\ge1$ and $V\ge Q^9$, we obtain uniformly
\begin{equation}\label{eq:mult}
 u_I=Vx_I(1+O(Q^{-6})),\qquad
 u_\varnothing=u_{\{j\}}=:U .
\end{equation}
Thus $W=d_0$, $\min_I u_I\ge Q^9/2$ and, since $x_{[n]}=m_\varnothing e^{-F_nL}$,
\[
 \frac W{u_{[n]}}=(1+o(1))\frac{W_{\R}}{m_\varnothing}e^{F_nL}
             =(1+o(1))e^{F_nL}.
\]

\begin{lemma}\label[lemma]{lem:ratios}
If $j\in I$, $|I|=l\ge2$ and $J=I\setminus\{j\}$, then
\begin{equation}\label{eq:ratios}
 Q^{1/2}\le \frac{u_I}{u_J}
  \le 2E_je^{-\mathsf a_lL}
  \le \beta_l p_j^{k-s_{l,j}}
        \begin{cases}
             1/K,& l\le b_*,\\
             \sqrt{\log K/K},& l>b_* .
        \end{cases}
\end{equation}
The weights in \eqref{eq:weights} satisfy
\begin{equation}\label{eq:tails}
 \sum_{|I|=1}w_I\le n e^K Q^{-1}w_\varnothing,\qquad
 \sum_{|I|\ge2}|I|w_I=o(Q^{-1})w_\varnothing .
\end{equation}
\end{lemma}

\begin{proof}
For $l\ge3$ the ratio $x_I/x_J$ is $E_je^{-\mathsf a_l L}$. For $l=2$ it has the additional factor $E_i/Q\in[e^{-K},1]$, where $J=\{i\}$. By \eqref{eq:mult},
\[
   \tfrac12 e^{-K}E_j e^{-\mathsf a_l L}
       \le u_I/u_J\le 2E_je^{-\mathsf a_l L}.
\]
The lower bound exceeds $Q^{1/2}$. For $l\le b_*$ the ceiling in \eqref{eq:early} gives $s_{l,j}L_j/L\le\bar F_l/2+2$. Hence by \eqref{eq:slack} and $\log(2K)<L$,
\[
   \mathsf a_l L-s_{l,j}L_j\ge\log(2K/\beta_l).
\]
This proves the last inequality of \eqref{eq:ratios} in the first range. In the second it follows directly from \eqref{eq:late} and $L_j\le L_+$.

For singletons $w_{\{j\}}/w_\varnothing=1/E_j$. For $|I|=l\ge2$ we have $w_I/w_\varnothing=(1+O(Q^{-6}))e^{-F_lL}$ by \eqref{eq:mult}. Summing first over $|I|=l$ and then over $l$, the same ratio estimate gives $\sum_{|I|\ge2}|I|w_I/w_\varnothing=O(n^2Q^{-4/3})=o(Q^{-1})$.
\end{proof}

\begin{proof}[Proof of \Cref{prop:blocks}]
It remains to verify \Cref{prop:section} for the multiplicities in \eqref{eq:mult} with $\rho=L/(8Q)$. They are all at least $U$ by \Cref{lem:ratios}, and $k/U=o(\beta_l)$ uniformly for $l\ge2$, since $U\ge Q^9/2$ and $\beta_l\ge e^{-4L-2K}=Q^{-o(1)}$.

For $I=J\cup\{j\}$ of size $l=1$ take $U$ copies of $\Lambda_{k,k-1/2}$. By \eqref{eq:regular} we may use
\[
        a_{j,I}=kL_j+L/4,\qquad b_{j,I}=\delta_1L ,
\]
since $E_j\le Q$ and $L_j\ge L$. For $l\ge2$ take $u=u_J$, $v=u_I$, $s=s_{l,j}$ and $\eta=\delta_l L/L_j$. By \Cref{lem:ratios}, \Cref{prop:spread} applies for $l\le b_*$ and \Cref{prop:ideal} for $l>b_*$. Indeed $1/K\le1/k$ and $\sqrt{\log K/K}\le\sqrt{\log k/k}$. Also $k\mid v$, and for $l>b_*$, \Cref{lem:rec} gives $s_l\mid k$ and $s_l\le h\le\log k$. Thus \eqref{eq:unequal} gives \eqref{eq:local} with
\[
    a_{j,I}=2s_{l,j}L_j-\delta_l L,\qquad
    b_{j,I}=\delta_l L,\qquad h_{j,J}=C'\beta_l L
\]
for an absolute $C'$ independent of $\epsilon$.

By \eqref{eq:mult} and \eqref{eq:tails}, $A_{\{j\}}=\log E_j+o(1)$ and for $l\ge2$, $A_I=F_lL+o(1)$, uniformly. Using the singleton coefficients for $l=1$ and \eqref{eq:room} for $l\ge2$, we obtain
\[
 \min\left\{\sum_{j\in I}a_{j,I}-A_I,\ \sum_{j\in I}b_{j,I}-1\right\}
                      \ge\tfrac12 l\delta_l L .
\]
Here $l\delta_l L\to\infty$ uniformly, by the two ranges of $\delta_l$. For nonempty $I$ the sum $B_I-h_I$ is at most $4KnLX^{-2}=o(1)$, using $w_{I\cup\{j\}}/w_I\le2X^{-2}$. Moreover $n\beta_{l+1}\le\epsilon l\delta_l$ for $l<n$ by \eqref{eq:early} and \eqref{eq:late} for large $d$. Choose $\epsilon$ so $C'\epsilon\le1/8$. Then $h_I\le l\delta_l L/8$, proving the first inequality of \eqref{eq:margin}.

For the second inequality, when $|I|=1$ we have $h_I\le C'Ln\beta_2=C'Ln e^{-4L-2K}$. For $|I|\ge2$ use $h_I\le |I|L$. Applying \eqref{eq:tails} gives
$\sum_{I\ne\varnothing}w_Ih_I=o(L/Q)w_\varnothing$.
As $W\le2w_\varnothing$, \Cref{prop:section} gives \eqref{eq:blocks}.
\end{proof}

\begin{lemma}\label[lemma]{lem:dimension}
For each sufficiently large integer $d$, take $L,Q,k,p_1,\ldots,p_n$ as in \Cref{lem:primes}, $G=\prod_{j=1}^n\F_{p_j}^k$ as in \Cref{prop:blocks}, and $F_n$ from \Cref{sec:exponents}. There is a unimodular lattice $\Lambda\subset\R^d$ with a faithful orthogonal action of $G$ satisfying \eqref{eq:criterion} for every nonempty proper $S\subset\mathcal I_n$ with $\tau_d=Q^7$. Each rational irreducible constituent occurs at least twice, and the fixed space dimension $m$ and the dimension $q$ of $Q_0$ satisfy
\[
        \log(d/m)=F_nL+o(1),\qquad q\ge d^2\exp(-2F_nL-O(1)).
\]
\end{lemma}

\begin{proof}
For $r=d-d_0<k$, the orthogonal sum $\Lambda=\Lambda_*\oplus\Z^r$ with trivial action on $\Z^r$ is unimodular. The action is faithful since every rational irreducible occurs, each with multiplicity at least $Q^9/2$.

For $\varnothing\ne S\subsetneq\mathcal I_n$ let $c,c'$ be the dimensions of $V_S$ before and after adjoining $\R^r$. The section covolume is unchanged and $c'\in\{c,c+r\}$. Hence
\[
 c'\log(d/c')\le c\log(d_0/c)+r(1+\log d).
\]
Indeed the change of ambient dimension contributes at most $c\log(d/d_0)\le r$, and the added coordinates contribute at most $r\log d$. With $a=\min(|S|,|\mathcal I_n\setminus S|)$, the multiplicity bound gives $\min(c,d_0-c)\ge Q^9a/2$. Thus \eqref{eq:blocks} yields
\[
 \mathcal H_\Lambda(S)-c'\log(d/c')
  \ge \frac{LQ^8}{128}a-r(1+\log d)\ge Q^7 a,
\]
since $a\ge1$ and $k(1+\log d)=Q^{o(1)}$.

The fixed space now has dimension $m=u_{[n]}+r$. Since $u_{[n]}\ge Q^9/2$ and $r<k$, \Cref{prop:blocks} gives
\[
 \log\frac dm=\log\frac{d_0}{u_{[n]}}
       +\log\left(1+\frac{r}{d_0}\right)
       -\log\left(1+\frac{r}{u_{[n]}}\right)=F_nL+o(1).
\]
The estimate for $q$ follows from $q\ge m(m+1)/2-1$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:construction}]
By \eqref{eq:primes} the group has odd order $M<d$ and $\log(d/M)=O(KL)$. Since $L\sim 2H/3$ by \eqref{eq:L} and $n\asymp K^2\asymp(T/L)^{2/3}$, we have
\[
       nL\asymp T^{2/3}L^{1/3}\asymp R_d,\qquad KL=o(R_d).
\]
Also $Q^7/\log d\to\infty$ since $KL/H\to\infty$. At $l=n$, \eqref{eq:coarse} gives $F_n/n=O(K/\sqrt n)=O(1)$. Thus \Cref{lem:dimension} gives $\log(d/m)=O(nL)=O(R_d)$, completing the proof.
\end{proof}

In particular, \eqref{eq:loss} gives $\log(d^3/(2^d\Delta_d^L))\le 2F_nL+O(KL)=O(R_d)$. Since $R_d=o(\log d)$, this proves the exponent $3-o(1)$ in the title.

\section{The explicit density bound}\label{sec:density}

To prove \Cref{thm:refined} we need the leading term of $F_n$ with an error of order $n/L$.

\begin{proposition}\label[proposition]{prop:Fn}
With the preceding choice of multiplicities,
\[
           F_n=(3+\lambda_*)n+\frac{\pi K^2}{16(2-\lambda_*)}
                        +O(n/L).
\]
\end{proposition}

\begin{proof}
By \eqref{eq:late}, for $l>b_*$,
\begin{equation}\label{eq:xi}
 l\xi_l-(l-1)\xi_{l-1}=s_l+\lambda_*+\varepsilon_l,\qquad
 \varepsilon_l=\frac{s_l\upsilon+\log(4/\beta_l)+10}L=o(1).
\end{equation}
On a sequence of steps with $s_l=s$, we seek an affine function $\Psi_s$ for which $l\Psi_s(\xi_l)$ is nearly constant. Subtracting $s+\lambda_*$ from $\xi_l$ cancels the constant part of \eqref{eq:xi}. We choose the slopes so that consecutive functions agree at $2s$. For each integer $s\ge2$ put
\[
                   \Psi_s(t)=(s-1-\lambda_*)(t-s-\lambda_*)\qquad(t\in\R).
\]
For $s=s_l$, \eqref{eq:xi} gives
\[
 l\Psi_s(\xi_l)-(l-1)\Psi_s(\xi_{l-1})
           =(s-1-\lambda_*)\varepsilon_l.
\]
Since $\Psi_s(2s)=\Psi_{s+1}(2s)$, setting $\Psi(t)=\Psi_s(t)$ on $[2s-2,2s]$ defines a continuous increasing function with $\Psi(t)=t^2/4+O(t)$. To determine which interval contains $\xi_n$ (\Cref{fig:psi-branches}), we show that for $b_*\le l\le n$,
\begin{equation}\label{eq:psi}
                   l\Psi(\xi_l)=\pi K^2/16+O(n/L).
\end{equation}

By \Cref{lem:rec}, $\xi_l$ decreases, $s_l$ is nonincreasing and $s_l\asymp K/\sqrt l$. The accumulated error in the affine identity satisfies
\begin{equation}\label{eq:errors}
             \sum_{b_*<l\le n}s_l\varepsilon_l=O(n/L).
\end{equation}
Indeed $\upsilon\sum_l s_l^2=O(\upsilon K^2\log(n/b_*))=O(n)$ since $\upsilon\log L=O(1)$. Also
\[
 \sum_l s_l\left(1+\log\frac n{l-1}\right)
       \ll K\sum_{l=1}^n\frac{1+\log(n/l)}{\sqrt l}=O(n).
\]
By \eqref{eq:late} the remaining sum to bound is $\sum_l s_l\log(1/\delta_{l-1})$. Monotonicity of $s_l$ bounds this by $O(h)+\sum_l s_l\log(1/\delta_l)$. In an interval with $s_l=s$ we have $l=O(n/s^2)$, so by \eqref{eq:coarse} each step decreases $\xi$ by at least $cs^3/n$ for an absolute $c>0$. At the $i$-th step of this interval,
\[
       \delta_l\ge\tfrac1{16}\min(1,10/L+(i-1)cs^3/n).
\]
There are $O(1+n/s^3)$ steps. The first contributes $O(\log L)$ to the sum of $\log(1/\delta_l)$, the rest $O(1+n/s^3)$ by comparison with $\int_0^1\log(1/x)\,dx=1$. Multiplying by $s$ and summing over $2\le s\le h$ gives $O(h^2\log L+n)=O(n)$, proving \eqref{eq:errors}.

At the initial index $b_*$, \eqref{eq:early} and the quadratic approximation to $\Psi$ give
\[
 b_*\Psi(\xi_{b_*})=\frac{\pi}{16}(K+3K/L)^2+O(K\sqrt{b_*})
             =\frac{\pi K^2}{16}+O(n/L).
\]
For $s=s_l$, \eqref{eq:late} and \eqref{eq:coarse} give $2s-2<\xi_{l-1}\le2s$ and $\xi_{l-1}-\xi_l\le2s/l\le2h/b_*=o(1)$. Thus $\Psi(\xi_l)=\Psi_s(\xi_l)$ unless $\xi_l<2s-2$. In that case $\xi_l$ lies in the adjacent interval, where the slope is smaller by one, so $|\Psi(\xi_l)-\Psi_s(\xi_l)|=2s-2-\xi_l\le2s/l$. Since $\xi_l$ decreases, this happens at most once for each $s$. The total error after multiplication by $l$ is at most $\sum_{s=2}^h2s=O(h^2)$. Summing the affine identity and using \eqref{eq:errors} proves \eqref{eq:psi}.

\begin{figure}[!ht]
  \centering
  \includegraphics[width=.68\linewidth]{psi-branches.pdf}
  \caption{The limiting function $\Psi_\infty$ is obtained by setting $\lambda_*=1/4$ in the definition of $\Psi$. The line $y=91/32$ meets the segment $s=3$ at $t=39/8$, strictly between the breakpoints $4$ and $6$.}
  \label{fig:psi-branches}
\end{figure}

Now $\pi K^2/(16n)\to91/32$, strictly between the limits $21/16$ and $77/16$ of $\Psi(4)$ and $\Psi(6)$, respectively (\Cref{fig:psi-branches}). By \eqref{eq:psi}, $\Psi(\xi_n)=\pi K^2/(16n)+O(1/L)$, so $4<\xi_n<6$ for all sufficiently large $d$. On the $s=3$ branch we have $\Psi_3(t)=(2-\lambda_*)(t-3-\lambda_*)$, whence
\[
            \xi_n=3+\lambda_*+\frac{\Psi(\xi_n)}{2-\lambda_*}.
\]
Substitution into $F_n=n(\xi_n-10/L)$ proves the proposition.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main,thm:refined}]
Using \Cref{lem:dimension} and \eqref{eq:primes} in \eqref{eq:loss}, then applying \Cref{prop:Fn}, we obtain
\begin{align*}
 \log\frac{d^3}{2^d\Delta_d^L}
 &\le 2F_nL+O(KL)\\
 &=2T^{2/3}L^{1/3}\left((3+\lambda_*)x_*+
       \frac{\pi}{16(2-\lambda_*)x_*^2}+O(1/L)\right)
\end{align*}
by $K=B_0/x_*$ and $n=x_*B_0^2(1+O(1/L))$. The relative error in $n$ contributes $O(T^{2/3}L^{-2/3})$ to $F_nL$, and $KL=o(T^{2/3}L^{-2/3})$. At $\lambda_*=1/4$ the function $(3+\lambda_*)x+\pi/(16(2-\lambda_*)x^2)$ is minimized at $x^3=2\pi/91$, explaining the choice of $x_*$.

Write $A(t)=(3+t)x_*+\pi/(16(2-t)x_*^2)$. From \eqref{eq:L} and $\log K=(H-\log L)/3-\log x_*$ we get
\begin{align*}
 L^{1/3}&=(2H/3)^{1/3}
     \left(1+\frac{\log H}{6H}+\frac{\log\log H}{2H}+O(1/H)\right),\\
 \lambda_*&=\frac{H-\log L-3\log x_*-3\log\log K}{6L}
       =\frac14-\frac98\frac{\log H}H-\frac38\frac{\log\log H}H+O(1/H).
\end{align*}
Direct substitution gives $A(1/4)=39x_*/8$, $A'(1/4)/A(1/4)=36/91$ and $2(2/3)^{1/3}A(1/4)=C_*$. The quadratic remainder in the Taylor expansion is $o(1/H)$. The coefficients of $\log H/H$ and $\log\log H/H$ after factoring out $C_*R_d$ are therefore
\[
       \frac16-\frac98\frac{36}{91}=-\frac{76}{273},
       \qquad
       \frac12-\frac38\frac{36}{91}=\frac{32}{91}.
\]
This proves \Cref{thm:refined}. Since $\Xi(H)<1$ for all sufficiently large $H$, \Cref{thm:main} follows.
\end{proof}

\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\end{document}